\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{latexsym,amsmath,amsfonts,amscd,amssymb}
\usepackage{microtype,booktabs,array,enumitem,needspace}
\usepackage{xcolor,tikz}
\usepackage{hyperref}

\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newtheorem{example}[theorem]{Example}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\bd}{\partial}
\newcommand{\x}{\times}
\newcommand{\ox}{\otimes}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\cA}{{\mathcal A}}

\newcommand{\cD}{{\mathcal D}}

\newcommand{\cH}{{\mathcal H}}

\newcommand{\cL}{{\mathcal L}}

\newcommand{\cP}{{\mathcal P}}

\newcommand{\cS}{{\mathcal S}}

\newcommand{\cU}{{\mathcal U}}

\newcommand{\cX}{{\mathcal X}}

\newcommand{\cW}{{\mathcal W}}

\newcommand{\CC}{{\mathbb C}}
\newcommand{\DD}{{\mathbb D}}
\newcommand{\EE}{{\mathbb E}}

\newcommand{\NN}{{\mathbb N}}

\newcommand{\QQ}{{\mathbb Q}}
\newcommand{\RR}{{\mathbb R}}
\newcommand{\TT}{{\mathbb T}}

\newcommand{\ZZ}{{\mathbb Z}}

\renewcommand{\a}{\alpha}
\renewcommand{\b}{\beta}
\renewcommand{\d}{\delta}
\newcommand{\g}{\gamma}
\newcommand{\e}{\varepsilon}
\newcommand{\eps}{\epsilon}

\renewcommand{\l}{\lambda}

\newcommand{\s}{\sigma}
\newcommand{\m}{\mu}
\newcommand{\n}{\nu}
\renewcommand{\o}{\omega}

\newcommand{\q}{\psi}

\newcommand{\z}{\zeta}

\newcommand{\D}{\Delta}

\renewcommand{\P}{\Phi}

\newcommand{\one}{\mathbf {1}}
\newcommand{\FF}{{\mathbb F}}

\newcommand{\SpecJ}{\cX_J}
\newcommand{\We}{\cW_{\star}}
\newcommand{\ww}{\mathsf W}
\newcommand{\wh}{\widehat}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\capq}{\operatorname{cap}_q}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cen}{\operatorname{cen}}
\newcommand{\projheight}{h_{\max}}
\newcommand{\af}{\cA_{\l}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\definecolor{ink}{HTML}{182D40}
\definecolor{jade}{HTML}{006276}
\definecolor{pale}{HTML}{EAF5F7}
\definecolor{clay}{HTML}{A74E27}
\definecolor{dim}{HTML}{436076}

\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\hypersetup{
  bookmarksdepth=2,
  colorlinks=true,linkcolor=blue!35!black,citecolor=blue!35!black,
  urlcolor=blue!35!black,
  pdftitle={The e\~ne product, the big Witt ring and the asymptotic spectrum of tensors},
  pdfsubject={Euclidean geometry and adelic comparison},
  pdfauthor={Antoine-Auguste Le Blanc},
  pdfkeywords={E\~ne product, big Witt ring, tensor spectrum, adelic tensors, Author Id \authorid}}
\ifdefined
\fi

\title[The e\~ne product and tensor spectra]{The e\~ne product, the big Witt ring\\
and the asymptotic spectrum of tensors\\[5pt]
{\normalfont\small\itshape Euclidean geometry and adelic comparison}}
\author[Antoine-Auguste Le Blanc]{Antoine-Auguste Le Blanc}
\thanks{Author Id: \texttt{\authorid}.}
\thanks{\textit{Disclaimer.} This paper was generated by GPT-6.3 Astra under the guidance of M. LeBlanc.}
\date{December 13, 2026}

\begin{document}
\pdfbookmark[1]{Title and abstract}{titlepage}
\begin{abstract}
The reciprocal characteristic polynomial turns tensor products of endomorphisms into
e\~ne products. We ask how far this correspondence extends to tensors with
independent local maps. Evaluating a sequence of Strassen spectral points on a tensor defines a real big Witt vector. We show that rationality on wires of dimensions two and
three forces every ghost to be the same matrix flattening rank. Two geometric
constructions then place functions themselves at the sites of a tensor.
One identifies the negative logarithm of an e\~ne square with Dirichlet energy. The other characterizes
a distance on positive divisors by spectral realizability, symmetry and contraction under ordinary multiplication. For sums of products of three wires we compute asymptotic subrank by minimizing a ghost polynomial. In the adelic setting we construct local Witt polynomials
from singular values and elementary divisors. We recover their normalized
parameters from the gaps in the adelic comparison and recover a projective
Weil height from a fixed number of consecutive ghosts. We conclude with
applications to tensor presentations, pairs of filtrations and conditional entropy.
\end{abstract}
\maketitle

\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\clearpage

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Introduction}\label{sec:intro}

A square matrix \(M\) can be treated either as an endomorphism or as a tensor
with two legs. The distinction affects even the identity matrix. Under a change
of basis of the endomorphism, \(I_2\) is fixed. Under independent changes on
its two legs it can become any invertible matrix. Consequently a characteristic
polynomial is a natural invariant of the first problem, while rank classifies
the second. What is the correct replacement for the characteristic polynomial
when we allow several legs and independent maps?

Three operations enter the answer. The first is addition of multiplicities in a
divisor. The second takes all pairwise products of the points of two divisors.
The third compares tensors by the local linear operations which transform one
into another. The first two operations give the e\~ne ring of P\'erez-Marco
\cite{PM} and, after inversion of the representing series, the big Witt ring
\cite{BPR,Len}. The third leads to Strassen's asymptotic spectrum
\cite{Str,WZ}. The common structure is a semiring equipped with a family of characters. Only the tensor problem starts with a
specified restriction order.

In his survey \emph{Notes on the Riemann Hypothesis}
\cite[§3.5, p.~30]{PMH}, P\'erez-Marco gives the e\~ne square of the
Riemann zeta function as a heuristic reason to believe the Riemann
Hypothesis. Section~\ref{sec:rh} expresses his argument in Witt ghost
coordinates.

\subsection{The basic correspondence}
For an endomorphism write \(D_M(z)=\det(I-zM)\). On the tensor side, choose
one spectral point \(F_n\) for each positive integer and let \(\P_T\) be
the unique real Witt vector with \(n\)-th ghost \(F_n(T)\). Our convention
is that the e\~ne unit is \(1-z\). The three columns of the following table
are compatible under the indicated maps.
\smallskip
\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Endomorphisms & Tensors with fixed parties & E\~ne series\\
\midrule
Zero-dimensional object & Zero tensor & \(1\)\\
One-dimensional identity & Simple nonzero tensor & \(1-z\)\\
Block sum & Direct sum at every party & Ordinary product\\
Kronecker product & Grouped tensor product & E\~ne product \(\star\)\\
\(\tr M^n\) & \(F_n(T)\) & \(g_n\)\\
\(M\mapsto M^m\) & Reindex \(F_n\mapsto F_{mn}\) & Witt Frobenius \(\Fr_m\)\\
\(M^{\ox m}\) & \(T^{\ox m}\) & E\~ne power \(\star m\)\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip
The reindexing in the penultimate row acts on the chosen family of characters.
No operation analogous to composition of endomorphisms is assumed on tensors.
This point becomes important at the finite places of a number field.

\subsection{Results and scope}
The simplest lift of a single spectral point is \(T\mapsto(1-z)^{F(T)}\).
Its exponent can be a noninteger. One might hope to remove this branch point
by keeping the first ghost and changing the others. Theorem~\ref{th:cut} rules
out any rational lift of this kind for a spectral point other than a cut rank.
Theorem~\ref{th:mero} describes exactly the possible entire correction to a
finite divisor when all the relevant wire functions are meromorphic in the plane.

We then use tensors in two different roles. In Sections~\ref{sec:hilbert}
and~\ref{sec:div}, the functions are the sites at which tensor legs are placed.
The theorems identify the metrics compatible with the specified operations on
functions. In Section~\ref{sec:cap}, a polynomial describes how a tensor is
assembled from three wires. Its first ghost computes the asymptotic subrank
by a minimization on \(xyz=q^2\). For the direct sum of the three wires of
dimension eight this gives \(12\), while all three flattening ranks are \(17\).

The arithmetic theory retains the coefficient sizes that arbitrary local
isomorphisms erase. We obtain a reconstruction theorem for local singular
parameters (Theorem~\ref{th:recover}) and two ways to recover the same
projective height, using short blocks of traces or matrix powers
(Theorems~\ref{th:window} and~\ref{th:jordan}). The second method detects a
logarithmic contribution from the Jordan blocks. A sum of binary wire lengths realizes the height
itself via centered local intervals (Proposition~\ref{th:interval}).
The last sections distinguish
what the Witt polynomials record about two filtrations from what survives
comparison across embeddings.

\par\medskip\noindent\textbf{Inputs.}\enspace
We use the geometric and arithmetic theorems of the OpenAI Math Release
preprints \cite{T,A} under their stated hypotheses. We recall the portions
of their arguments needed to locate the algebraic constructions. In particular
we do not reprove the existence of Euclidean spectral flats or the arithmetic
transport theorem. Results numbered in this article are proved here or explicitly
attributed. No priority claim is intended.

\par\medskip\noindent\textbf{Notation.}\enspace
The tensor ground field is \(k\), whereas \(K\) denotes a number field.
The scalar variable of a Witt vector is \(z\), occasionally \(t\) when the
coefficient ring has several variables. The notation \(\log\) means natural
logarithm. Prices in the Euclidean sections use \(\log_2\). Starting with the
adelic comparison we work in natural units. We write \(W(S)\) for geometric
mean width and \(\ww(A)\) for the big Witt ring.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Divisors, the e\~ne product and Witt vectors}\label{sec:witt}
\subsection{Multiplicative convolution}
For a commutative monoid \(M\), finite formal integer combinations of points
of \(M\) have a distributive multiplication defined by
\[
 \left(\sum_a m_a[a]\right)*\left(\sum_b n_b[b]\right)
 =\sum_{a,b}m_an_b[ab].
\]
Over a field, identify \([a]\), \(a\ne0\), with \(1-az\). The parameter \(a\)
is the reciprocal of the zero. Multiplying reciprocal zeros also multiplies
zeros. Negative coefficients encode poles. For example
\[
 ((1-az)(1-bz))\star((1-cz)(1-dz))
 =(1-acz)(1-adz)(1-bcz)(1-bdz).
\]
The coefficient of \(z^j\) in such a product is symmetric separately in the
two lists. The fundamental theorem of symmetric polynomials expresses it
integrally in their elementary symmetric functions. Its degree in each list
is \(j\), so only the first \(j\) elementary functions of either list occur.
Appending zero parameters leaves the answer unchanged. These universal
polynomials define the operation on power series over any commutative unital
ring. The ring identities can be checked on indeterminates and then specialized.
This argument avoids assuming that split polynomials are dense over the given
ring, an issue discussed in \cite[§8]{BPR}.

\subsection{Two conventions for the same ring}
Write \(\We(A)=1+zA[[z]]\) for the e\~ne convention over a commutative ring \(A\).
Addition is ordinary multiplication of series. Multiplication is \(\star\), with
\[
 L_a=1-az,\qquad L_a\star L_b=L_{ab},\qquad 0_{\star}=1,\qquad 1_{\star}=L_1.
\]
The usual big Witt convention with Teichm\"uller representative \((1-az)^{-1}\)
is obtained by \(f\mapsto f^{-1}\). In particular
\((f\star g)^{-1}=f^{-1}*_{\ww}g^{-1}\). Following \cite[§§5--7]{BPR}, use the sign
appropriate to \(L_a\) and define
\[
 -z\frac{f'(z)}{f(z)}=\sum_{n\ge1}g_n(f)z^n,\qquad
 f(z)=\prod_{d\ge1}(1-a_dz^d),\qquad
 g_n(f)=\sum_{d\mid n}d\,a_d^{\,n/d}.
\]
The \(a_d\) are the Witt coordinates. Each \(g_n\) is a ring homomorphism, so
\(g_n(fg)=g_n(f)+g_n(g)\) and \(g_n(f\star g)=g_n(f)g_n(g)\).
Over a \(\QQ\)-algebra the ghost map is an isomorphism onto \(A^{\NN_{>0}}\).
In positive characteristic its injectivity may fail.

For example, the product on two individual Euler factors is explicit. With
\(d=\gcd(m,n)\) and \(\ell=\operatorname{lcm}(m,n)\),
\[
 (1-az^m)\star(1-bz^n)=(1-a^{n/d}b^{m/d}z^\ell)^d .
\]
Indeed only multiples of \(\ell\) give nonzero ghosts on both factors. Checking
the identity over \(\ZZ[a,b]\) and specializing proves it in all characteristics.
\subsection{Ghost coordinates and the Witt operators}
The Euler factorization above is unique. Having removed the first \(m-1\)
factors, take \(a_m\) to be the negative of the coefficient at degree \(m\)
in the remaining series. Logarithmic differentiation gives the ghost formula
without dividing by an integer. In particular if \(A\) is torsion-free as an
additive group, the recursion makes the ghost map injective. For \(A=\FF_p\), \(1-z^p\) has every ghost zero. Over a \(\QQ\)-algebra the inverse map is
\begin{equation}\label{eq:invghost}
 (b_n)_{n\ge1}\longmapsto
 \exp\left(-\sum_{n\ge1}\frac{b_n}{n}z^n\right).
\end{equation}
Thus if \(\log f=\sum u_nz^n\), \(\log h=\sum v_nz^n\), then
\(\log(f\star h)=-\sum n u_n v_n z^n\). Equivalently, writing
\(D f=-zf'/f\) and \(\odot\) for the Hadamard product, we have
\(D(f\star h)=Df\odot Dh\). Over \(\CC\) the identity holds in the common
disk of convergence of the indicated series.

The Witt Frobenius and Verschiebung are characterized on ghosts by
\begin{equation}\label{eq:FV}
 g_n(\Fr_m f)=g_{mn}(f),\qquad V_m f(z)=f(z^m),\qquad
 g_n(V_m f)=
 \begin{cases}m g_{n/m}(f)&m\mid n,\\0&m\nmid n.\end{cases}
\end{equation}
On split series \(\Fr_m L_a=L_{a^m}\). The product
\(\prod_{\o^m=1} f(\o z)\) equals \((\Fr_m f)(z^m)\) over \(\CC\).
The resulting formulas are integral by symmetry or by applying the Euler
factor formula to obtain
\(\Fr_m(1-az^j)=(1-a^{m/b}z^{j/b})^b\), \(b=\gcd(m,j)\).
In particular \(\Fr_m V_m f=f^m\), where the exponent denotes an ordinary
power. For an e\~ne power, \(g_n(f^{\star m})=g_n(f)^m\).

\subsection{What determinants already give}
For an endomorphism \(M\), let \(D_M(z)=\det(I-zM)\). By \cite[§7]{PM},
\[
 D_{M\oplus N}=D_MD_N,\qquad D_{M\ox N}=D_M\star D_N,\qquad
 g_n(D_M)=\tr(M^n).
\]
Triangularization proves the identities over \(\CC\), and universal polynomial
identities extend them to all commutative rings. A two-leg tensor, however, admits
independent basis changes on its two legs. The matrices \(I_2\) and
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\) are equivalent this way,
while their determinants \(D_M\) over \(\RR\) differ. The tensor problem therefore
requires a construction invariant under mutual restriction.
The coefficient \([z^j]D_M=(-1)^j\tr(\bigwedge^j M)\) connects exterior
powers to ghost coordinates by Newton's identities. One formulation of
Almkvist's theorem \cite{Alm,Ram} identifies the reduced Grothendieck ring of
endomorphisms of finitely generated projective \(A\)-modules with the rational
Witt vectors. Here reduction removes the classes of zero endomorphisms,
and the rational vectors are the quotients of polynomials with constant
term one. For a finite free module the map is \(D_M\) in the present convention.
For example \(D_{I_2}=(1-z)^2\) and \(D_{\left(\begin{smallmatrix}0&1\\1&0
\end{smallmatrix}\right)}=1-z^2\) over \(\CC\). Their matrix ranks agree.

\subsection{Counting points as a comparison example}
For varieties \(X,Y\) over \(\FF_q\), write \(N_n(X)=\#X(\FF_{q^n})\).
The reciprocal of the usual zeta series is the vector of
\eqref{eq:invghost} with ghosts \(N_n(X)\). Disjoint unions add counts and
products multiply them, so \(Z_{X\x Y}^{-1}=Z_X^{-1}\star Z_Y^{-1}\)
\cite{Ram}. In this example the extension degrees specify the ghost index
canonically. For tensors one must explain which sequence of characters
plays that role.

\subsection{The e\~ne square of the Riemann zeta function}\label{sec:rh}
Write \(\overline{\star}\) for the arithmetic e\~ne product, taken
prime by prime in the centered variable \(X_p=p^{-(s-1/2)}\) as in
\cite[§3.5]{PMH}. The local factor of \(\z(s)\) is
\(f_p(X)=(1-p^{-1/2}X)^{-1}\) at \(X=X_p\). Its Witt ghosts are
\(g_n(f_p)=-p^{-n/2}\). Squaring these ghosts gives \(p^{-n}\), hence
\[
 (f_p\star f_p)(X)=1-p^{-1}X,\qquad
 (\z\,\overline{\star}\,\z)(s)
 =\prod_p(1-p^{-(s+1/2)})=\frac{1}{\z(s+1/2)} .
\]
The product on the right converges absolutely and is nonzero for
\(\Re s>1/2\). If the finite divisor rule carried over without
cancellation, a zero \(\rho\) with \(\Re\rho>1/2\) paired with
\(\bar\rho\) would give a zero at
\[
 \tfrac12+(\rho-\tfrac12)+(\bar\rho-\tfrac12)
 =2\Re\rho-\tfrac12>\tfrac12 .
\]
This is the heuristic of \cite[p.~30]{PMH}. The local Witt identity
is exact. Passing to the global divisor requires more, since the
additive convolution of the infinite divisors need not be locally
finite.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The ordered semiring of tensors}\label{sec:tens}
Fix a finite set \(J\) of at least two parties and any field \(k\). Let \(\cS_J\) be
the semiring of tensors up to mutual restriction, with direct sum at every party
and tensor product grouped at each party. Write \(T\le U\) when local linear maps
send \(U\) to \(T\). The compact spectrum \(\SpecJ\) consists of the monotone
unital semiring homomorphisms \(F:\cS_J\to\RR_{\ge0}\). For nonzero \(T\),
\(1\le F(T)\le \rk(T)\). \cite[§§2.1--2.2]{T}
A tensor is an element of \(\bigotimes_{i\in J}V_i\) with all \(V_i\) finite
dimensional. A restriction is the action of \(\bigotimes_i A_i\) for linear
maps on the local spaces. The product groups \(V_i\ox V'_i\) at each
party and the direct sum places the arrays in disjoint blocks in
\(\bigotimes_i(V_i\oplus V'_i)\). The direct sum of \(r\) units is the diagonal
\[
 \D_J(r)=\sum_{j=1}^r\bigotimes_{i\in J}e_j .
\]
Thus \(\rk(T)=\min\{r:T\le\D_J(r)\}\), while subrank
\(Q_{\rm sub}(T)=\max\{r:\D_J(r)\le T\}\). A nonzero tensor supplies the
unit by projecting onto a nonzero coefficient. These comparisons prove the
bounds on \(F\), and the defining axioms are closed in the product of those
bounded intervals, proving compactness. Any nonempty proper cut gives a
spectral point by the matrix rank of the corresponding flattening.

\subsection{Asymptotic restriction and comparison}
The preorder \(U\lesssim T\) means that
\(U^{\ox n}\le\D_J(k_n)\ox T^{\ox n}\) with
\(k_n^{1/n}\to1\). Tensor powers make rank submultiplicative and subrank
supermultiplicative. Strassen's spectral duality \cite{Str,WZ} identifies
\[
 \lim_n\rk(T^{\ox n})^{1/n}=\max_{F\in\SpecJ}F(T),\qquad
 \lim_n Q_{\rm sub}(T^{\ox n})^{1/n}=\min_{F\in\SpecJ}F(T).
\]
Moreover \(U\lesssim T\) is equivalent to \(F(U)\le F(T)\) at every spectral
point. By \cite[Lem.~2.2]{T}, strict comparison for two nonzero
tensors at every spectral point permits a single constant \(k_n=K_0\) in
the comparison of all powers.

\subsection{Prices, wires and the choice of a scale}
For \(\varnothing\ne I\subseteq J\), let \(\D_I(q)\) denote the diagonal
on \(I\) with trivial legs elsewhere. A wire is \(E_{ab}(q)=\D_{\{a,b\}}(q)\).
For a spectral point \(F\), put \(d_F(a,b)=\log_2 F(E_{ab}(2))\).
Contracting successive wires at their common party gives the triangle
inequality. Comparison of integer powers gives
\(F(\D_I(q))=q^{\log_2 F(\D_I(2))}\). Note that direct sums on \(I\)
and on \(J\) attach their tags to different sets of parties.

A price on a set of sites is compatible if grouping coincident legs and
adjoining trivial legs leave its value unchanged and on every finite set \(S\)
of positive diameter it is a positive multiple of \(\log_2 F_S\) for a spectral
point on \(S\). Its value on the binary wire must equal the distance. For a
nonzero tensor at a single site it is zero. At fixed sites it adds on products
and combines direct sums by
\[
 H(T\oplus U)=w\log_2(2^{H(T)/w}+2^{H(U)/w}),\qquad
 w=H(\D_S(2)).
\]
An ordinary sum in fixed spaces is a restriction of a direct sum. The cost of
choosing among \(m\) alternatives is at most \(w\log_2m\) above their largest
price. Dividing by the tensor power makes subexponential numbers of choices
negligible.

\begin{theorem}[Geometric inputs from \cite{T}]\label{th:geo}
Over any field, every real Hilbert space has a compatible system whose prices
are homogeneous under positive dilation and depend only on labeled distances.
For every finite nonempty set \(S\) of sites the shared-label price is
\[
 H(\D_S(q))=W(S)\log_2 q,\qquad
 W(S)=\sqrt{2\pi}\,\EE\max_{s\in S}\la G,s\ra ,
\]
where \(G\) is standard Gaussian on a finite-dimensional span containing the sites.
The formula for diagonals holds in every compatible system on a whole Euclidean
flat. Every spectral space embeds, preserving all prices, in a complete geodesic
CAT(0) spectral space.
\end{theorem}
These are Theorems 1.1, 4.3, 5.3 and 6.1 of \cite{T}. The normalization follows
from \(\sqrt{2\pi}\EE(Z)_+=1\) for a standard normal \(Z\). In particular a
segment has its own length as width. On the plane the formula is half the perimeter
of a nondegenerate polygon. Indeed averaging its support function over directions
gives the perimeter divided by \(2\pi\), by integrating separately on the normal
cones of the vertices. The mean Gaussian radius in the plane is \(\sqrt{\pi/2}\). The existence assertion on arbitrary
tensors is crucial. Averaging cut log ranks can measure lengths but lose
direct-sum additivity. If two tensors have ranks \((2,1)\) and \((1,2)\) on
two cuts, the geometric mean gives \(\sqrt2\) for each and \(3\) for their sum.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Witt vectors of spectral points}\label{sec:lifts}
Call a unital semiring map \(\P:\cS_J\to\We(\RR)\) \emph{monotone in the ghosts}
if \(T\le U\) implies \(g_n(\P(T))\le g_n(\P(U))\) for every \(n\).
This is an extra order condition. It does not concern the signs of Taylor coefficients.

\begin{proposition}\label{th:lift}
Unital semiring maps \(\cS_J\to\We(\RR)\) monotone in the ghosts are in bijection with sequences
\((F_n)_{n\ge1}\) in \(\SpecJ\). The two directions are
\[
 F_n(T)=g_n(\P(T)),\qquad
 \P(T)(z)=\exp\!\left(-\sum_{n\ge1}F_n(T)\frac{z^n}{n}\right).
\]
Thus \(\P(T\oplus U)=\P(T)\P(U)\) and
\(\P(T\ox U)=\P(T)\star\P(U)\).
\end{proposition}

\begin{proof} Each ghost is a ring homomorphism. Its composite with \(\P\) is nonnegative
by comparison with the zero tensor. Conversely the exponential is the inverse ghost
map over \(\RR\), and the rank bound gives convergence for \(|z|<1\). \end{proof}

The constant sequence \(F_n=F\) gives \(\P_F(T)=(1-z)^{F(T)}\). Its exponent
is an effective real dimension. The Teichm\"uller representative \(1-F(T)z\) has ghosts \(F(T)^n\),
which generally fail direct-sum additivity for \(n>1\). Tensor powers give
\(\star\)-powers. Witt Frobenius replaces \(F_n\) by \(F_{mn}\).

\subsection{Test case on three sites}
In the notation of \cite[Thms.~1.1 and 5.3]{T}, fix a set \(J\) of distinct Euclidean
sites with normalized mean width \(W(J)>0\). For the selected compatible system,
\[
 F_J(T)=2^{H(T)/W(J)},\qquad
 F_J(\D_I(q))=q^{W(I)/W(J)}\qquad(\varnothing\ne I\subseteq J).
\]
Here \(\D_I(q)\) shares a single \(q\)-valued label on \(I\) and has trivial
legs elsewhere. For an equilateral triangle of side one, \(W(J)=3/2\).
A binary wire \(E_{ab}(2)=\D_{\{a,b\}}(2)\) has price one.
\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Tensor on the triangle & \(H\) & \(F_J\) & \(\P_{F_J}\)\\
\midrule
One binary edge & \(1\) & \(2^{2/3}\) & \((1-z)^{2^{2/3}}\)\\
One bit shared on all sites & \(3/2\) & \(2\) & \((1-z)^2\)\\
Three independent binary edges & \(3\) & \(4\) & \((1-z)^4\)\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip
The exponent on one edge is nonintegral. The corresponding germ has a branch
point at \(1\). The normalization by \(W(J)\) is essential because a direct sum
on a proper subset does not separate blocks at the other parties. In this constant
lift the price can be read from the local exponent at \(z=1\),
\[
 H(T)=W(J)\log_2\!\left(\lim_{z\to1^-}\frac{\log\P_{F_J}(T)(z)}{\log(1-z)}\right)
 \qquad (T\ne0).
\]
\subsection{Rationality and integrality}
For a nontrivial bipartition \(C\mid J\setminus C\), let \(r_C(T)\) be the matrix
rank after grouping the legs on each side. The two sides of a cut are unordered.
All rationality statements below concern a series as a function of \(z\), with
real coefficients allowed.

\begin{theorem}[Rigidity of the wire functions]\label{th:cut}
Let \(\P\) be as in Proposition~\ref{th:lift}. Either one of the
following assumptions suffices.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\topsep}{3pt}
\item Every binary wire series \(\P(E_{ab}(2))\) has integer coefficients.
\item For every pair \(a,b\), the two wire series \(\P(E_{ab}(2))\) and
\(\P(E_{ab}(3))\) are rational functions.
\end{itemize}
There is then a single cut \(C\) such that, for every tensor \(T\),
\[
 \P(T)(z)=(1-z)^{r_C(T)}.
\]
Conversely each fixed cut satisfies both assumptions.
\end{theorem}

\par\medskip\noindent\textbf{Proof. Step 1. Binary distances.}\enspace
For a spectral point \(F\), let \(d(a,b)=\log_2F(E_{ab}(2))\).
Contracting two successive wires proves the triangle inequality. Multiplying
dimensions by tensor products and comparing powers of \(q\) to powers of two gives
\[
 0\le d(a,b)\le1,\qquad F(E_{ab}(q))=q^{d(a,b)} .
\]
Indeed \(2^{\lfloor m\log_2q\rfloor}\le q^m\le 2^{\lceil m\log_2q\rceil}\).
Apply monotonicity on wire dimensions and take \(m\)-th roots.

Suppose the distances are all \(0\) or \(1\). There must be at least two
zero-distance classes. Otherwise the binary wires of a spanning tree have
product value one, yet they supply \(\D_J(2)\), of value two, by equating
the incident labels. There cannot be three classes. Choosing one party in each
would give a triangle of independent binary wires of value \(2^3=8\). Up to
relabeling, its tensor is
\[
 \sum_{i,j,\ell=1}^{2} e_{ij}\ox e_{j\ell}\ox e_{\ell i},
\]
the \(2\x2\) matrix multiplication tensor. Its rank is at most seven by
Strassen's integral identity \cite{S}, valid over every field.

There are exactly two classes. Transport each leg to a representative of its
class. Moving a leg of dimension \(q\) from \(a\) to \(b\) changes the logarithm
of the value by at most \(d(a,b)\log_2 q\), by supplying a wire in each direction
\cite[(2.2)]{T}. The value is therefore unchanged. The resulting matrix is equivalent
to a wire of dimension its rank, so \(F=r_C\). Thus a common binary distance
table for all the \(F_n\), taking only values \(0,1\), determines the conclusion.

\par\medskip\noindent\textbf{Step 2. Integral coefficients.}\enspace
For any integral series in \(\We(\ZZ)\) its Euler coordinates \(a_d\) are integral
by successive removal of the lowest nonconstant term. The ghost formula in Section~\ref{sec:witt}
gives \(g_{pn}\equiv g_n\pmod p\) for every prime \(p\). Indeed the terms with
\(p\mid d\) vanish modulo \(p\) and the others agree by Fermat's congruence.
For a binary wire both ghosts are integers in \([1,2]\), so they coincide.
Factoring \(n\) into primes gives \(g_n=g_1\) on every binary wire. Step 1 applies.

\par\medskip\noindent\textbf{Step 3. Rational functions.}\enspace
Fix one pair of parties. For its binary and ternary wires set
\[
 x_n=F_n(E_{ab}(2)),\qquad y_n=F_n(E_{ab}(3))=x_n^\a,\qquad
 \a=\log_2 3.
\]
Here \(1\le x_n\le2\), and \(\a\) is irrational since no positive power of \(2\)
is a power of \(3\). A normalized rational function is a product of finitely many
\((1-\b z)^{m_\b}\) with signed integer multiplicities. Consequently
\[
 x_n=\sum_\b m_\b\b^n,\qquad y_n=\sum_\b l_\b\b^n,
 \qquad m_\b,l_\b\in\ZZ .
\]
The bases are distinct nonzero complex numbers after collecting terms. An absent
base has coefficient zero.

\lead{Isolating a base} If a finite sum \(\sum b_\b\b^n\) is \(O(s^n)\)
for \(s>0\), every coefficient with \(|\b|>s\) vanishes. Its generating series is
analytic for \(|z|<1/s\), whereas a nonzero such coefficient gives an uncancelled
pole at \(1/\b\). Hence boundedness excludes all bases of modulus greater than one.

For \(|\b|=1\), \(\b\ne1\), Ces\`aro averaging gives
\[
 m_\b=\lim_{N\to\infty}\frac1N\sum_{n=1}^N(x_n-3/2)\b^{-n}.
\]
Its modulus is at most \(1/2\), forcing \(m_\b=0\). Thus \(x_n\to m_1=c\)
where \(c\) is the integer \(1\) or \(2\).

\lead{The decisive comparison} If any other binary base survives, take the
largest remaining modulus \(0<r<1\). Taylor expansion at \(c\) gives
\[
 y_n-c^\a-\a c^{\a-1}(x_n-c)=O(r^{2n}).
\]
The left side is a finite exponential sum. Since \(r>r^2\), at every surviving
binary base \(\b\) with \(|\b|=r\) its coefficient must vanish. This gives
\[
 l_\b=\a c^{\a-1}m_\b
 \quad\text{with}\quad c^{\a-1}\in\{1,3/2\}.
\]
The right side is irrational and the left side integral. This contradiction proves
\(x_n=c\) for every \(n\). Applying Step 1 simultaneously to all pairs proves the
rational case. Conversely a matrix flattening rank is a spectral point, so its
constant-ghost lift is an integral polynomial. \hfill\(\square\)

\par\smallskip\noindent \textbf{Consequence.} A non-cut spectral point cannot occur even as the first
ghost of such a rational lift. Allowing all the other ghosts to vary cannot repair
this. For instance, for the equilateral triangle of Section~\ref{sec:lifts} a binary edge has first
ghost \(2^{2/3}\). This conclusion uses monotonicity of \emph{every} ghost.
The unrestricted endomorphism identity in Section~\ref{sec:witt} imposes no such order.

\par\medskip\noindent\textbf{Other wire dimensions.}\enspace
The binary dimension confines an integer multiplicity to an interval of length
one. The ternary dimension supplies an irrational derivative at both endpoints.
The same proof works with any integer \(q\ge3\) that is not a power of two,
since \(\log_2 q\) is then irrational and \(2^{\log_2 q-1}=q/2\). The \(2^k\)-dimensional wires already come from tensor powers of the binary wire.
\subsection{Meromorphic continuation of wire functions}
Rationality in Theorem~\ref{th:cut} can be weakened if one allows an entire factor.
This distinguishes information carried by the divisor from information in the
Taylor coefficients of its zero-free factor.

\begin{theorem}\label{th:mero}
Suppose the series for all wires of dimensions two and
three in Proposition~\ref{th:lift} extend meromorphically to \(\CC\). There is a fixed cut
\(C\) and for each tensor an entire function \(h_T\), with \(h_T(0)=0\), such that
\[
 \P(T)(z)=(1-z)^{r_C(T)}\exp h_T(z).
\]
Equivalently, for every \(R>1\), \(F_n(T)-r_C(T)=O_{R,T}(R^{-n})\).
In particular, every tensor series then extends to an entire function.
\end{theorem}

\begin{proof} For a wire series \(f\), its exponential expression makes it holomorphic
and zero-free on \(|z|<1\). Choose \(R>1\) whose circle misses its zeros and
poles. Removing all divisor factors in that disk leaves a nonvanishing
holomorphic function on a neighborhood of the closed disk. Cauchy estimates
for its logarithmic derivative give
\[
 g_n(f)=\sum_{|a|<R}(\ord_a f)\,a^{-n}+O_R(R^{-n}),
\]
where the sum is over zeros and poles. Apply this to the two wires of a fixed
pair, with a common \(R\). The unit-circle argument in the preceding proof still gives the binary
multiplicity \(c\in\{1,2\}\) at \(1\) and excludes other unit-circle points.

If there is another binary divisor point, take one of smallest modulus \(1/r>1\)
and choose \(R>1/r\). The finite sums in the Taylor comparison now give a remainder
\(O(s^n)\) with \(s=\max\{r^2,R^{-1}\}<r\). The same irrationality contradiction
excludes that point. Hence \(x_n=c+O_R(R^{-n})\) for every \(R>1\).

By compactness of \(\SpecJ\), a cluster point of the sequence realizes the limiting
binary distances, so Step 1 gives a fixed cut \(C\). For \(F_n\), distances inside a
class are \(O_R(R^{-n})\), and between representatives the distance is
\(1+O_R(R^{-n})\). Transporting the finitely many legs of a fixed nonzero \(T\)
within the two classes and then evaluating the matrix gives
\[
 \log_2 F_n(T)=\log_2 r_C(T)+O_{R,T}(R^{-n}).
\]
The case \(T=0\) is immediate. The asserted factorization follows by taking
\(h_T(z)=-\sum_{n\ge1}(F_n(T)-r_C(T))z^n/n\). Cauchy estimates
on \(zh'_T\) prove the converse. \end{proof}

\subsection{An example with nonzero entire correction}
On three parties, use the spectral point of \cite[Thm.~1.1]{T} at the collinear
positions \((0,e^{-n^2},1)\) for ghost \(n\). The mean width is always one.
Moving the middle leg to the origin gives
\(F_n(T)=r_{\{1,2\}}(T)+O_T(e^{-n^2})\) by \cite[(2.2)]{T}, yet the first two
parties have binary value \(2^{e^{-n^2}}\). Every tensor image is entire and this
wire image is nonrational. Its divisor alone cannot recover the moving site.
\subsection{Encoding all spectral comparisons}
The entire corrections of Theorem~\ref{th:mero} arise when the spectral points approach one cut
very rapidly. The opposite choice, sampling the full spectrum, allows a single
Witt series per tensor to decide every spectral inequality.

\lead{An encoding valid over every field}
Set \(A=C(\SpecJ,\RR)\) and \(\wh T(F)=F(T)\). With the topology of pointwise
convergence on the compact spectrum, \(\wh T\in A\). There is a canonical map
\[
 T\longmapsto (1-z)^{\wh T}\in\We(A).
\]
Its ghosts are copies of \(\wh T\), and evaluation at \(F\) gives the lift of Proposition~\ref{th:lift}.
All comparisons \(F(T)\le F(U)\) are equivalent to pointwise comparison of these
functions. The strict comparison lemma \cite[Lem.~2.2]{T} says that for nonzero
\(T,U\), strict inequality everywhere implies
\(T^{\ox m}\le\bigoplus_{j=1}^{K} U^{\ox m}\) for one \(K\) and all \(m\).

\subsection{A single real series and its natural boundary}
Assume \(\SpecJ\) has a countable dense subset. This holds for countable \(k\)
because the tensor formats and coefficient arrays can then be enumerated.
It also holds for the projection of the spectrum to any countable collection
of test tensors. Fix a cut rank \(F_*\) and list a dense family \(G_j\),
\(j\ge0\), repeating each member infinitely often. In Proposition~\ref{th:lift} set
\[
 F_{2^j}=G_j,\qquad F_n=F_* \quad\text{for all other }n.
\]
By density, \(g_n(\P(T))\le g_n(\P(U))\) for all \(n\) if and only if
\(F(T)\le F(U)\) for all \(F\). For the strict comparison lemma the corresponding
condition is \(\sup_n F_n(T)/F_n(U)<1\), by compactness.

\begin{proposition}\label{th:gapseries}
For this choice, if \(F\mapsto F(T)\) is constant
then \(\P(T)=(1-z)^{F_*(T)}\). If it is nonconstant, the unit circle is a
natural boundary for \(\P(T)\).
\end{proposition}

\begin{proof} Write \(b_j=G_j(T)-F_*(T)\). The bounded coefficients \(b_j\) do not tend to
zero in the nonconstant case, since a value different from \(F_*(T)\) occurs
infinitely often. The part of the logarithmic derivative left after
subtracting the cut contribution is
\[
 -z\frac{\P(T)'(z)}{\P(T)(z)}-F_*(T)\frac{z}{1-z}
   =\sum_{j\ge0} b_j z^{2^j}.
\]
If \(\P(T)\) continued through an arc, the right side would be holomorphic on
a smaller arc avoiding \(1\) and zeros. Choose a smooth angular cutoff \(\q\)
supported there with Fourier coefficient \(\wh\q(0)=1\). Multiply the radial
boundary values by \(\q\). The Fourier coefficient at \(2^k\) is
\(\sum_j b_j\wh\q(2^k-2^j)=b_k+o(1)\). Indeed rapid decay gives absolute
convergence, and the other frequencies have gaps at least \(2^{k-1}\).
But Fourier coefficients of the smooth localized function tend to zero.
This is a contradiction. \end{proof}

This natural boundary depends on the sampling of the spectral points. A fixed spectral point can always be represented
by the constant sequence of Proposition~\ref{th:lift}.
\subsection{The converse question for positive factors}
One can also apply the definition of a spectral point directly to e\~ne polynomials.
The choice of order matters. Consider the semiring \(\cP\) consisting of
the empty product \(1\) and the finite products \(P=\prod_i L_{a_i}\) with
\(0<a_i\le1\) and at least one \(a_i=1\). Order it by all the inequalities
\(g_n(P)\le g_n(Q)\), \(n\ge1\). Every nonzero element lies between the
multiplicative unit \(L_1\) and \(\deg P\) copies of it.

\begin{proposition}\label{th:reverse}
The monotone unital semiring homomorphisms from
\(\cP\) to \(\RR_{\ge0}\) are precisely
\[
 P\longmapsto g_n(P)=\sum_i a_i^n \quad(n=1,2,\ldots),\qquad
 P\longmapsto g_\infty(P)=\#\{i:a_i=1\}.
\]
Thus this spectrum is the one-point compactification of the positive integers.
\end{proposition}

\begin{proof} Each listed function is monotone, including the pointwise limit \(g_\infty\).
Conversely let \(\chi\) be such a homomorphism. For \(0<a\le1\) put
\(u(a)=\chi(L_1L_a)-1\). Then \(0\le u(a)\le1\), \(u(1)=1\) and \(u\)
is nondecreasing. By adjoining enough copies of \(L_1\) to group every \(L_a\)
with a unit and cancelling their numerical contributions,
\(\chi(P)=\sum_i u(a_i)\). Expanding
\((L_1L_a)\star(L_1L_b)=L_1L_aL_bL_{ab}\) gives \(u(ab)=u(a)u(b)\).

If \(u(a)=0\) for some \(a<1\), then for every \(b<1\) some power \(b^m\) lies
below \(a\), so \(u(b)=0\). This is \(g_\infty\). Otherwise
\(-\log u(e^{-t})\) is nondecreasing and additive for \(t\ge0\), hence linear.
Thus \(u(a)=a^s\) for \(s\ge0\). From \(L_1 L_{1/2}^2\le L_1^2\) in the chosen
order we get \(s\ge1\).

If \(k<s<k+1\) with integer \(k\ge1\), the quantity
\[
 (2^k2^{-n}-1)(2^{k+1}2^{-n}-1)
 =1+2^{2k+1}4^{-n}-(2^k+2^{k+1})2^{-n}
\]
is nonnegative at every positive integer \(n\), but negative at \(s\).
The positive and negative parts on the right are sums of ghosts of factors
\(L_1,L_{1/4},L_{1/2}\). Adding \(L_1\) as a common summand puts both in
\(\cP\). Monotonicity of \(\chi\) now gives a contradiction. Finally
the values on \(L_1L_{1/2}\) separate the listed characters and converge to
the value of \(g_\infty\). \end{proof}

On the tensor side, a sequence of spectral points
determines a Witt series. On this ordered semiring of positive divisors, the
individual ghosts and their limit exhaust the spectral points. The converse
calculation depends on the stated order and makes no claim about a canonical
order on the entire big Witt ring.
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Exterior powers and the crossing construction}\label{sec:ext}
The geometric input above uses two levels of linear algebra. Exterior powers
supply intermediate spaces of controlled dimension. Creation and contraction
operators supply maps between them. The distinction explains what one can
recover from a characteristic series.
The proof of geodesic convexity in \cite[§3.2, pp.~13--14]{T} uses the exterior
algebra of \(k^Q\). The three auxiliary wire dimensions are the absolute values
of adjacent coefficients of a single Witt polynomial,
\[
 \det(I-zI_Q)=(1-z)^Q,\qquad
 R_b=\dim\bigwedge\nolimits^b k^Q=\binom Qb .
\]
The two ratios used in the proof are
\[
 \frac{R_{b+1}}{R_b}=\frac{Q-b}{b+1},\qquad
 \frac{R_{b-1}}{R_b}=\frac{b}{Q-b+1} \qquad (1\le b\le Q-1).
\]
The dimensions are integers, counted before any reduction modulo the characteristic.
Choosing \(b\) makes the ratios \(Q^{\pm s+o(1)}\) for any \(-1\le s\le1\).
The two ways to move the marked index come from the operator identity
\(D_jL_i+L_iD_j=\d_{ij}I\) for contraction and exterior multiplication.

\subsection{A graded version of the same polynomial}
For the shifted crossing in \cite[Thm.~4.1, pp.~17--19]{T}, a state is a finite
set \(I\subseteq\ZZ_{\ge0}\) with energy \(h(I)=\sum_{i\in I}(i+1/2)\).
Use \(z\) for occupancy and \(x\) for twice the energy. The diagonal one-particle
operator \(A_x\) has entries \(x,x^3,x^5,\ldots\). Its finite truncations give
an \(x\)-adically convergent determinant in \(\We(\ZZ[[x]])\),
\[
 \cD(z,x)=\prod_{i\ge0}(1-zx^{2i+1})
  =\sum_I(-z)^{|I|}x^{2h(I)},\qquad
 g_n^{\,z}(\cD)=\frac{x^n}{1-x^{2n}}.
\]
Thus \((-1)^m[z^m]\cD=\tr(\bigwedge^m A_x)\). At \(x=e^{-\l/2}\)
the paper's partition function is \(Z(\l)=\cD(-1,x)\). Taking the log gives
\[
 \log Z(\l)=\sum_{n\ge1}\frac{(-1)^{n+1}}{n}
 \frac{1}{2\sinh(n\l/2)}
 \ \sim\ \frac{1}{\l}\sum_{n\ge1}\frac{(-1)^{n+1}}{n^2}
 =\frac{\pi^2}{12\l}.
\]
After multiplication by
\(\l\), the absolute terms are bounded by \(1/n^2\). The counting argument
of \cite[p.~19]{T} gives \(\log_2\#\{I:h(I)\le H\}\sim c\sqrt H\) with
\(c=\pi/(\sqrt3\log 2)\). The shifted intermediate energies \(E+H\pm s\)
therefore give the two exponents \(\sqrt{t^2+u^2\pm\d}\) under the scaling
\(H=(nt/c)^2,\ E=(nu/c)^2,\ s=\lfloor\d n^2/c^2\rfloor\).

\par\smallskip\noindent \textbf{What the e\~ne square counts.} Tensoring the one-particle operators gives
\[
 (\cD\star_z\cD)(z,x)=\prod_{i,j\ge0}(1-zx^{2(i+j+1)})
                    =\prod_{r\ge1}(1-zx^{2r})^r.
\]
At \(z=1\) its reciprocal is the MacMahon product. Tensoring two exterior
state spaces instead multiplies their partition functions in the ordinary way.
The crossing identity also needs the creation and deletion operators. Traces
alone do not give the two factorizations.

One can see the difference in growth directly. With \(x=e^{-\l/2}\),
\[
 -\log\big((\cD\star_z\cD)(1,x)\big)
 =\sum_{n\ge1}\frac{1}{4n\sinh^2(n\l/2)}
 \ \sim\ \frac{\z(3)}{\l^2}.
\]
After multiplication by \(\l^2\), the terms are dominated by \(1/n^3\)
and converge to \(1/n^3\). The new exponent of the scale comes from tensoring the modes.
\subsection{From state counting to an inner product}
In the shifted crossing identity of \cite[Thm.~4.1]{T}, two independent wires
of dimensions \(2^{nt+o(n)}\), \(2^{nu+o(n)}\) are the ordinary sum of two
tensors having small ranks on different crossing cuts. Their respective upper
exponents are \(\sqrt{t^2+u^2+\d}\) and \(\sqrt{t^2+u^2-\d}\), for
\(|\d|<t^2+u^2\). The e\~ne square of the mode determinant above describes
a different counting problem. The actual factorization comes from reversing
two normally ordered products of fermion fields, extracting a coefficient,
and using a unimodular matrix of minors to restore the desired identity.

Suppose a normed plane could be realized spectrally and its dual norm violated
\[
 \|a+b\|_*^2+\|a-b\|_*^2\le2(\|a\|_*^2+\|b\|_*^2).
\]
Writing \(t=\|a\|_*, u=\|b\|_*\), the violation permits a shift for which both
rank exponents are strictly below the corresponding \(\|a\pm b\|_*\).
For supporting functionals at smooth unit directions this permits moving the
two centers of each factorization apart with a strict first-order reduction
in total cost. The ordinary sum costs only \(O(1)\) extra, contradicting
the initial wire price at scale \(n\). Lemma 4.2 of \cite{T} supplies the
approximation by smooth directions and the precise argument. The resulting
quadratic rigidity will be used twice below through the four-point inequality.

\Needspace{10\baselineskip}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The Hilbert geometry of an e\~ne square}\label{sec:hilbert}
The preceding sections associated a function with a tensor. We now reverse
the order of construction. Each function is a site, and a tensor with \(s\)
legs can be placed at any \(s\) such functions.
\subsection{An inner product from one boundary value}
Use the e\~ne convention \((1-az)\star(1-bz)=1-abz\). Write
\(f^\#(z)=\overline{f(\bar z)}\). For a zero-free holomorphic function \(f\) on
the unit disk \(\DD\) with \(f(0)=1\), normalize \(\log f(0)=0\) and write
\[
 \log f(z)=-\sum_{n\ge1}g_n(f)\frac{z^n}{n},\qquad
 g_n(fh)=g_n(f)+g_n(h),\qquad g_n(f\star h)=g_n(f)g_n(h).
\]
Define
\(\cH=\{f:\sum_{n\ge1}|g_n(f)|^2/n<\infty\}\) within this class of functions.
Under \(f\mapsto(g_n(f)/\sqrt n)_n\) this becomes a complex Hilbert space
with vector addition \(fh\), scalar multiplication
\(f^\l=\exp(\l\log f)\) and origin \(1\). Every square-summable
sequence gives such a holomorphic logarithm by Cauchy--Schwarz.

\par\smallskip\noindent \textbf{The e\~ne pairing.} For \(f,h\in\cH\), put \(Q(f)=(f\star f^\#)(1)\).
Then
\[
 B(f,h)=-\log\big((f\star h^\#)(1)\big)
 =\sum_{n\ge1}\frac{g_n(f)\overline{g_n(h)}}{n}
 =\frac1\pi\int_{\DD}\frac{f'}{f}\overline{\frac{h'}{h}}\,\dd A .
\]
In particular \(0<Q(f)\le1\), and the real Hilbert distance is
\[
 d(f,h)^2=-\log Q(f/h)
 =\log\frac{|(f\star h^\#)(1)|^2}{Q(f)Q(h)}.
\]

Here the logarithm at \(1\) means the radial limit of the logarithm fixed at \(0\).
Its series converges absolutely by Cauchy--Schwarz. The area formula follows by
orthogonality of the powers of \(z\). This is the classical Dirichlet norm of
\(\log f\) \cite{AF}. The real inner product used for placements is \(\Re B\).

\subsection{Recovering the full e\~ne product from distances}
Given \(|z|\le1\), set \(u(w)=h^\#(\bar z w)\). Then
\(-\log((f\star h)(z))=B(f,u)\). Since \(B\) is linear in its first argument,
polarization gives
\[
 4B(f,u)=d(f,u^{-1})^2-d(f,u)^2
    +i\big(d(f,u^{-i})^2-d(f,u^{i})^2\big).
\]
Thus four squared wire lengths recover the analytic e\~ne product, including
the imaginary part of its normalized logarithm.

\subsection{A coefficient inequality valid for all formal series}
For any \(f_1,\ldots,f_s\in1+z\CC[[z]]\), \(\l\ge0\), and integer \(m\ge0\),
\[
 \left([z^m](f_i\star f_j^\#)^{-\l}\right)_{i,j=1}^s\succeq 0 .
\]
Indeed each coefficient matrix of \(-\log(f_i\star f_j^\#)\) is a positive
semidefinite Gram matrix. Expand the entrywise exponential and use that entrywise
products of Gram matrices are Gram matrices of the corresponding tensor products.
\subsection{Which norm is forced by the Witt operators?}
Call a distance \emph{spectral} if there exists a compatible system of
prices as in Section~\ref{sec:tens} whose binary wire distances coincide with it.
For a normed real vector space, spectral realizability is equivalent to the
parallelogram law. Indeed \cite[(4.5)]{T} applied to the four points
\(0,x,x+y,y\) gives
\[
 \|x+y\|^2+\|x-y\|^2\le2\|x\|^2+2\|y\|^2 .
\]
Replacing \(x,y\) by \(x+y,x-y\) gives the reverse. Polarization defines a real
inner product. Conversely \cite[Thm.~1.1]{T} supplies compatible prices on the Hilbert
completion over every tensor ground field. Merely choosing a Hilbert norm does
not fix its weights. The following two conditions use the e\~ne and Witt operations.

\begin{theorem}[Dirichlet norm]\label{th:energy}
On functions with polynomial logarithm let \(N(f)\) be a
complex norm of \(\log f\), with \(N(\exp(-z))=1\). Suppose \(N(f/h)\) is a
spectral distance. Write \(e_m(z)=\exp(-z^m/m)\). Assume that
\[
 N(e_m\star f)\le N(f),\qquad N(f(z^m))=\sqrt m\,N(f)\quad(m\ge1).
\]
Then \(N(f)^2=-\log Q(f)\). Conversely this norm satisfies all the assumptions,
and its completion is \(\cH\).
\end{theorem}

\begin{proof} The four-point test and complex homogeneity give a Hermitian norm.
The ghosts of \(e_m\) are the coordinate vector at \(m\). Hence \(e_m\star f\)
is an idempotent coordinate projection. A contractive projection in a Hilbert
space is orthogonal, since \(\|x\|\le\|x+\l y\|\) for \(x\) in its range,
\(y\) in its kernel and every scalar \(\l\). All coordinates are therefore
orthogonal. Since \(e_1(z^m)=e_m(z)^m\), scaling gives
\(m^2N(e_m)^2=m\). Expanding the polynomial logarithm now gives
\(N(f)^2=\sum_m |g_m(f)|^2/m\). The converse follows from this formula and
the Hilbert realization theorem. \end{proof}

\subsection{An equivalent single Witt condition}
After the four-point test, one may replace both displayed conditions by
\(\Fr_m^*=V_m\), where \(g_n(\Fr_m f)=g_{mn}(f)\) and \(V_m f=f(z^m)\).
Indeed \(V_m e_1=e_m^m\) and \(\Fr_m e_n=1\) unless \(m\mid n\).
Thus \(\la e_m,e_n\ra=0\) unless both \(m\mid n\) and \(n\mid m\).
At \(m=n\) one gets \(mN(e_m)^2=1\). The converse is immediate by reindexing.
These are conditions on the Witt operations in addition to spectral realizability.

\subsection{An analytic alternative}
Retain the spectral distance and the complex norm, with the same normalization. Suppose the norm is defined on logarithms holomorphic near the closed
disk, is continuous under uniform convergence on a common larger disk, and is
invariant under \(u\mapsto u\circ\varphi-u(\varphi(0))\) for disk automorphisms.
Rotations make the monomials orthogonal. Write \(a_n=N(\exp(z^n))^2\).
Differentiating orthogonality of the images of \(z^n,z^{n+1}\) at \(s=0\) for
\(\varphi_s(z)=(z+s)/(1+sz)\) gives \(-n a_{n+1}+(n+1)a_n=0\), since the
derivative of \(\varphi_s^n\) is then \(n(z^{n-1}-z^{n+1})\) before centering.
Thus \(a_n=n\) under the same normalization. Taylor approximation gives the
same norm. Compare the classical Hilbert space characterization in \cite{AF}.
\subsection{Geodesics and the four-point identity}
The CAT(0) conclusions of \cite[§4]{T} become exact identities in the Hilbert space
\(\cH\). The geodesic from \(f\) to \(h\) is \(m_t=f^{1-t}h^t\) for \(0\le t\le1\).
For a third function \(u\), expansion of squared distances gives
\[
 Q(u/m_t)=\frac{Q(u/f)^{1-t}Q(u/h)^t}{Q(f/h)^{t(1-t)}}.
\]
There is also a precise four-point identity for \(a,b,c,v\in\cH\),
\[
 \underbrace{Q(a/b)Q(b/c)Q(c/v)Q(v/a)}_{\text{four sides}}
 =\underbrace{Q(a/c)Q(b/v)}_{\text{two diagonals}}\,Q(ac/(bv)).
\]
The product over the sides is at most that over the diagonals. Equality holds
exactly when \(ac=bv\), equivalently when the two diagonals share a midpoint.
In fact, replacing \(Q(v)\) by the formal series \(v\star v^\#\)
in both identities also works, by comparing individual ghosts. The inequality
uses evaluation at \(1\), where \(Q\le1\). These identities are algebraic
and hold independently of the tensor realization.

\subsection{From an e\~ne inequality to an exact sum of tensors}
The conversion theorem of \cite[Thm.~12.1]{T} gives another interpretation
of the square in the preceding identities. This time one needs a test over
the \emph{full} asymptotic spectrum. For an edge \(e=ij\) between parties
define the function
\[
 u_e(F;z)=\exp\big(-z\log_2 g_1(\P_F(E_{ij}(2)))\big)
           =\exp(-z d_F(i,j)).
\]
It lies in \(\cH\) and its squared norm is \(d_F(i,j)^2\).
For a multiset \(D\) of edges of positive rational masses \(p_e\), set
\[
 \Theta_D(F)=\prod_{e\in D}Q(u_e(F))^{p_e},\qquad
 W_D(b)=\bigotimes_{e=ij\in D} E_{ij}(2^{b_e}),\qquad
 \|b\|_p^2=\sum_{e\in D} b_e^2/p_e.
\]
Use the analogous notation for a connected spanning multigraph \(S\) of
supply edges with positive rational masses \(q_e\). The demand and supply
widths are nonnegative integers.

\begin{corollary}\label{th:motif}
Suppose \(\Theta_D(F)\ge\Theta_S(F)^\eta\) for every \(F\in\SpecJ\),
where \(\eta\ge0\). For any \(\eta'>\eta\) there is an exact ordinary sum
\[
 W_D(b)=\sum_\xi\Big(\bigotimes_{i\in J}A_{i,\xi}\Big)W_S(c_\xi),
 \qquad \|c_\xi\|_q^2\le\eta'\|b\|_p^2+O(1).
\]
The number of terms is polynomial in \(1+\max_e b_e\) for fixed data.
\end{corollary}
\begin{proof}
Taking negative logarithms gives precisely the squared distance hypothesis
of \cite[Thm.~12.1]{T}. Its index description uses a fixed number of integers
of size \(O(1+\max_e b_e)\), giving the asserted term count. The reason for
the reciprocal masses in the conclusion is the duality
\(\sup_{\|b\|_p\le1,\ b\ge0}\sum b_e d_e=(\sum p_e d_e^2)^{1/2}\)
for real widths. In the proof in \cite{T}, a finite set of rational supply
choices suffices by compactness, after allowing strict slack. Spectral
comparison applies to their direct sum. Expanding its tensor powers and
collecting terms gives the ordinary sum of images in the conclusion.
\end{proof}

For example, take \(D=\{13,24\}\), \(S=\{12,23,34,41\}\), all masses one.
The four-point inequality \cite[(4.5)]{T} verifies the hypothesis with
\(\eta=1\). This constant is sharp for polynomially many terms. With
\(b_{13}=b_{24}=n\), the cut \(12\mid34\) has demand rank \(2^{2n}\).
Only edges \(23,41\) cross it in the supply, so every term has rank at most
\(2^{c_{23}+c_{41}}\). A bound with \(\eta'<1\) would give
\(c_{23}+c_{41}\le\sqrt{4\eta'n^2+O(1)}\), impossible by subadditivity
of rank even after summing polynomially many terms. The use of all spectral
points in the criterion is important. Checking just the Hilbert examples
would leave the hypothesis of the conversion theorem unproved.

\subsection{Which e\~ne factors act by contractions?}
For a formal series \(p\in 1+z\CC[[z]]\), the map \(M_p:f\mapsto p\star f\)
acts diagonally on ghosts. It extends from the polynomial logarithms to a bounded
operator on \(\cH\) precisely when \(C_p=\sup_{n\ge1}|g_n(p)|<\infty\).

\begin{theorem}\label{th:mult}
Assume \(C_p<\infty\). The optimal constant for
\[
 d(p\star f,p\star h)\le C_p\,d(f,h)
\]
is \(C_p\). If the tensor price system is the one of \cite[Thm.~6.1]{T}, the same
optimal constant works simultaneously for every nonzero tensor \(T\),
\[
 H(T;p\star f_1,\ldots,p\star f_s)\le C_p H(T;f_1,\ldots,f_s).
\]
\end{theorem}

\begin{proof} The diagonal operator norm is \(C_p\), tested on the vectors \(e_n\).
The second inequality follows from the contraction property \cite[pp.~28--29]{T}.
Binary wires recover distances, proving sharpness for the whole family. \end{proof}

For instance \((1-az)\star f=f(az)\), with optimal constant \(|a|\) when
\(|a|\le1\). Also \(H(T;V_m f_i)=\sqrt m\,H(T;f_i)\) and
\(H(T;\Fr_m f_i)\le\sqrt m\,H(T;f_i)\) by adjointness and similarity.
The full space \(\cH\) need not be closed under \(\star\). For example take
\(g_{2^j}(f)=2^{j/3}\), all other ghosts zero, for \(j\ge1\). Then \(f\in\cH\)
and \(f\star f\notin\cH\).

\subsection{Rational isometries}
An isometric multiplier has \(|g_n(p)|=1\) for all \(n\). If \(p\) is rational,
write \(g_n(p)=\sum m_\b\b^n\) with distinct nonzero bases and nonzero
integer multiplicities. Boundedness excludes \(|\b|>1\) by the poles of the
generating series. If the smallest modulus were \(r<1\), the coefficient at the
base \(r^2\) in \(|g_n(p)|^2\) would be \(\sum_{|\b|=r}m_\b^2>0\), impossible
for a constant sequence. At modulus one the constant coefficient is then
\(\sum m_\b^2=1\). Thus precisely \(p=(1-az)^{\pm1}\), \(|a|=1\), occur.
\subsection{Simultaneous tensor prices}
Place each leg at a function \(f_i\in\cH\). Over any field, \cite[Thms.~1.1 and 6.1]{T}
gives one compatible system \(H\) on this whole space. An ordinary common factor
is a translation, so \(H(T;uf_i)=H(T;f_i)\). Joint convexity becomes
\[
 H(T;f_i^{1-t}h_i^t)\le(1-t)H(T;f_i)+tH(T;h_i).
\]
Here an indexed expression in the placement argument denotes the full tuple.
For \(S=\{f_1,\ldots,f_s\}\) of positive diameter, let \(W(S)\) be its mean
width normalized to give a segment its length. The expression
\(2^{H(T;f_i)/W(S)}\) is simultaneously multiplicative under tensor products,
additive under direct sums on \(S\) and monotone under local restrictions.

\subsection{A single label shared by several functions}
Let \(X_i\) be centered real Gaussian variables with covariance
\(\EE X_i X_j=\Re B(f_i,f_j)\). The mean-width theorem \cite[Thm.~5.3]{T} gives
\[
 H(\D_S(q))=(\log_2q)W(S),\qquad
 W(S)=\sqrt{2\pi}\,\EE\max_i X_i .
\]
Thus the full price of a shared label is determined by the pairwise boundary
values of e\~ne products. For three sites it is \((\log_2 q)/2\) times the sum of
the three distances. For a finite family \(U\), put \(SU=\{fu:f\in S,u\in U\}\).
The support functions of their convex hulls add under vector addition, so
\(W(SU)=W(S)+W(U)\). An additional copy of an existing label at
\(\prod_i f_i^{\a_i}\), \(\a_i\ge0,\ \sum_i\a_i=1\), costs zero by
\cite[Prop.~5.2]{T} and the restriction that discards the copy.

\begin{theorem}\label{th:median}
For integers \(w_i>0\), the largest asymptotic price at
prescribed leg dimensions is the weighted geometric median cost
\[
 \sup_{\substack{m\ge1,\ T\ne0\\ T\in\bigotimes_i k^{\,2^{mw_i}}}}
 \frac{H(T;f_i)}m
 =
 \min_{u\in\cH}\sum_i w_i\sqrt{-\log Q(f_i/u)} .
\]
A minimizing \(u\) can be taken to be \(\prod_i f_i^{\a_i}\) with
\(\a_i\ge0\), \(\sum_i\a_i=1\).
\end{theorem}

\begin{proof} A tensor can be prepared at any center and its legs transported to the
given sites. This proves the upper bound. The exact extension theorem
\cite[Thm.~3.1 and p.~13]{T} gives equality at a center in an extension of the
\emph{whole} spectral space. By \cite[Thm.~4.3]{T} embed this extension in a complete
CAT(0) space. The old finite convex hull is compact and remains geodesically
convex by uniqueness of segments. Let \(u\) be a nearest point of this hull to
the new center \(p\). For any old site \(f_i\), (4.4) of \cite{T} on the segment from
\(u\) to \(f_i\), at parameter \(t>0\), and minimality give
\[
 d(p,u)^2\le d(p,f_i)^2-(1-t)d(u,f_i)^2 .
\]
Letting \(t\downarrow0\) shows that projection does not increase any of the
distances. The old hull therefore already attains the optimal cost. \end{proof}

The square of this cost has a formula involving only the pairwise e\~ne squares,
\[
 \inf_{\substack{\a_i>0\\\sum\a_i=1}}
 \left(\sum_i\frac{w_i^2}{\a_i}\right)
 \left(\sum_{i<j}\a_i\a_j[-\log Q(f_i/f_j)]\right).
\]
Indeed for fixed \(u\) the infimum of
\((\sum_i w_i^2/\a_i)\sum_i\a_i d(f_i,u)^2\) is the square of the weighted
sum of distances by Cauchy--Schwarz, using \(\a_i\propto w_i/d(f_i,u)\)
or a limit. For fixed \(\a\), minimization over \(u\) gives the weighted variance.
\subsection{Linear factors in the disk}
For \(|a|<1\) put \(L_a=1-az\). Its ghosts are \(a^n\), so direct substitution gives
\[
 d(L_a,L_b)^2=\log\frac{|1-a\bar b|^2}{(1-|a|^2)(1-|b|^2)}
  =-\log\!\left(1-\left|\frac{a-b}{1-a\bar b}\right|^2\right).
\]
The expression is invariant under every simultaneous disk automorphism of
the parameters. Hence every price of \cite[Thm.~6.1]{T} on these sites has this
invariance. For split polynomials \(f=\prod_i L_{a_i}\), \(h=\prod_j L_{b_j}\),
with all parameters in the open disk, the mixed pairing uses the finite product
\((f\star h^\#)(1)=\prod_{i,j}(1-a_i\bar b_j)\).

\Needspace{16\baselineskip}
\subsection{Two different prices on an equilateral triangle}
Consider the three functions
\[
 (f_1,f_2,f_3)=(1,\exp z,\exp(e^{i\pi/3}z)).
\]
In the first complex
coordinate these form a unit equilateral triangle. The centroid minimizes the
sum of the distances by symmetry and convexity.
\begin{center}
\begin{tikzpicture}[scale=.90,line join=round]
\coordinate (a) at (-1.35,0);\coordinate (b) at (1.35,0);
\coordinate (c) at (0,2.33827);\coordinate (m) at (0,.77942);
\draw[draw=jade,fill=pale,line width=1pt] (a)--(b)--(c)--cycle;
\foreach \drawvarp in {a,b,c} {\draw[clay,line width=.9pt] (m)--(\drawvarp);\fill[jade] (\drawvarp) circle(2pt);}
\fill[clay] (m) circle(2.4pt);
\node[left] at (a) {$1$};\node[right] at (b) {$e^z$};
\node[above] at (c) {$\exp(e^{i\pi/3}z)$};
\node[anchor=west,text width=7.6cm] at (2.65,1.15) {One shared bit has price \(3/2\), half the perimeter.\\[6pt]
For arbitrary tensors with three legs of dimension \(2^m\), Theorem~\ref{th:median} gives supremal price per bit \(\sqrt3\), the sum of the three radii.};
\end{tikzpicture}
\end{center}

\subsection{When the boundary value diverges}
Let \(f,h\) be normalized rational functions without zeros or poles inside
\(\DD\). Denote by \(m_f(a)\) the signed multiplicity of the factor \(1-az\).
Put \(f_r(z)=f(rz)\) and similarly for \(h\). Then
\[
 \lim_{r\uparrow1}\frac{d(f_r,h_r)^2}{-\log(1-r^2)}
 =\sum_{|a|=1}|m_f(a)-m_h(a)|^2 .
\]
Indeed the mixed terms involve \(-\log(1-r^2a\bar b)\). Only \(a=b\) on the
unit circle contributes to the limit. The resulting pseudometric forgets factors
with \(|a|<1\). Its quotient lies in \(\ell^2(\TT)\), so again admits the complete
tensor price system.

\par\smallskip\noindent For \(P_m=1-z^m\), write \(l=\operatorname{lcm}(m,n)\) and \(b=\gcd(m,n)\).
Then \(P_m\star P_n=(1-z^l)^b\), and the boundary distance satisfies
\[
 d_\bd(P_m,P_n)^2=m+n-2\gcd(m,n).
\]
It counts the symmetric difference of the two sets of roots of unity. Thus the
square root of this arithmetic expression is a spectral wire metric.

Before taking the boundary limit the exact identity is
\[
 d(P_m(rz),P_n(rz))^2=
 \log\frac{(1-r^{2l})^{2b}}
 {(1-r^{2m})^m(1-r^{2n})^n}.
\]
It follows from the same Euler factor calculation and illustrates why the
divergent factor is exactly \(-\log(1-r^2)\).
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Mean width and the geometry of divisors}\label{sec:div}
The analytic model forgets no ghost but requires a summability condition.
Here we keep finite positive divisors, take convex hulls and obtain a geometry
in which the e\~ne product itself acts by translations.
Let \(V\) be a finite-dimensional Euclidean space and take its additive group
algebra \(A=\ZZ[V]\), with \(X^aX^b=X^{a+b}\). For a finite nonempty multiset
\(S\) of sites put \(P_S(z)=\prod_{a\in S}(1-zX^a)\). In this construction the
factors record sites. In Proposition~\ref{th:lift} the series records values of a tensor.
The two constructions have different domains.
\[
 P_SP_T=P_{S\sqcup T},\qquad P_S\star P_T=P_{S+T},\qquad
 g_n(P_S)=\sum_{a\in S}X^{na},
\]
where \(S+T\) records all pair sums with multiplicity. For a finite sum of
monomials write \(\Newt\) for the convex hull of its exponent vectors. Then
\[
 \frac1n\Newt(g_n(P_S))=\conv S,\qquad
 \conv(S+T)=\conv S+\conv T .
\]
This realizes e\~ne multiplication as Minkowski addition after taking convex hulls.

\subsection{An explicit approximation with an error bound}
Let \(\mathrm{ev}_v(X^a)=\exp\la v,a\ra\) and write
\(h_S(v)=\max_{a\in S}\la v,a\ra\). Positivity gives
\[
 0\le \frac1n\log\mathrm{ev}_v(g_n(P_S))-h_S(v)
       \le\frac{\log|S|}{n}.
\]
Taking \(G\) standard Gaussian in \(V\), the normalized mean width in
\cite[Thm.~5.3]{T} is \(W(S)=\sqrt{2\pi}\,\EE h_S(G)\). In particular,

\begin{proposition}\label{th:width}
In the Euclidean system of \cite{T}, the price of a shared
label is
\[
 H(\D_S(q))=(\log_2q)\lim_{n\to\infty}
       \frac{\sqrt{2\pi}}{n}\,\EE\log\!\left(\sum_{a\in S}e^{n\la G,a\ra}\right).
\]
The finite expression overestimates the price by at most
\(\sqrt{2\pi}(\log_2q)\log|S|/n\). Repeated sites can be merged in the limit.
\end{proposition}

For the price \(L_q(P_S)=H(\D_S(q))\), the multiplicativity of each ghost
now gives \(L_q(P_S\star P_T)=L_q(P_S)+L_q(P_T)\), already visible before
taking the limit. The Gaussian formula also turns \cite[Prop.~5.2]{T} into the bound
\[
 H(U')-H(U)\le(\log_2 q)\sqrt{2\pi}\,
   \EE\big(\la G,b\ra-h_S(G)\big)_+
\]
when a tensor \(U\) already shares a \(q\)-valued label on \(S\) and \(U'\)
appends a copy at \(b\). Inside \(\conv S\) the cost is zero, since discarding
the copy is a restriction. The bound is exact for a diagonal. Signed divisors
can cancel extreme monomials, so the positive multiset hypothesis matters.

\subsection{A product of shared labels}
Suppose \(S_j\) are sets of sites and the tensor is the independent product of the
diagonals \(\D_{S_j}(q_j)\) in their common placement. Its price is
\[
 \sum_j(\log_2 q_j) W(S_j)
   = W\!\left(\sum_j(\log_2 q_j)\conv S_j\right).
\]
Thus one can compute this price by forming the e\~ne product of the polynomials
\(P_{(\log_2 q_j)S_j}\) and taking the width of its first ghost's Newton polytope.
This identifies prices, without asserting a restriction between the tensors.
\Needspace{17\baselineskip}
\subsection{The three edges of a triangle}
Take \(S=\{a,b,c\}\), \(m=a+b+c\), and \(L=1-zX^m\). The triangle argument
in \cite[p.~26]{T} has an exact identity before taking convex hulls,
\[
 L\,\big(P_{\{a,b\}}\star P_{\{b,c\}}\star P_{\{c,a\}}\big)
  = L\star P_S\star P_{-S}.
\]
Of the eight sums on the left inside parentheses, two equal \(m\), and six are
\(m+x-y\) for distinct labels \(x,y\in S\). The ordinary factor \(L\) supplies
the third copy of \(m\). The right side lists precisely these nine terms.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\begin{scope}[shift={(0,0)}]
\coordinate (a) at (-1,-.60);\coordinate (b) at (1,-.60);\coordinate (c) at (0,1.05);
\draw[fill=pale,draw=jade,line width=1.1pt] (a)--(b)--(c)--cycle;
\foreach \drawvarx/\drawvarp in {a/left,b/right,c/above} \fill[jade] (\drawvarx) circle(2.2pt) node[\drawvarp,ink] {$\drawvarx$};
\node[font=\small] at (0,-1.23) {$S$};
\end{scope}
\begin{scope}[shift={(4.15,0)}]
\draw[clay,line width=1.4pt] (-1,-.60)--(1,-.60);
\draw[jade,line width=1.4pt] (1.09,-.55)--(.09,1.10);
\draw[dim,line width=1.4pt] (-.09,1.10)--(-1.09,-.55);
\foreach \drawvarx/\drawvary in {-1/-.60,1/-.60,1.09/-.55,.09/1.10,-.09/1.10,-1.09/-.55}
  \fill[ink] (\drawvarx,\drawvary) circle(1.7pt);
\node[font=\small] at (0,-1.23) {Three edge segments};
\end{scope}
\begin{scope}[shift={(8.3,.09)},scale=.59]
\draw[fill=pale,draw=jade,line width=1pt] (-2,0)--(-1,-1.65)--(1,-1.65)--(2,0)--(1,1.65)--(-1,1.65)--cycle;
\foreach \drawvarx/\drawvary in {-2/0,-1/-1.65,1/-1.65,2/0,1/1.65,-1/1.65}
  \fill[jade] (\drawvarx,\drawvary) circle(3.2pt);
\fill[clay] (0,0) circle(4.4pt) node[right=1pt,ink,font=\small] {$\times 3$};
\node[font=\small] at (0,-2.24) {$S-S$ with multiplicities};
\end{scope}
\end{tikzpicture}
\end{center}
The additional center leaves the hull unchanged. By translation invariance,
reflection symmetry and Minkowski additivity of width, the identity gives
\(2W(S)=\|a-b\|+\|b-c\|+\|c-a\|\). This explains the factor two in \cite[Fig.~1]{T}.

\subsection{The body representing an arbitrary tensor price}
Fix \(r\ge2\) legs, \(V=\RR^d\), and the isometry-invariant system of
\cite[Thm.~6.1]{T}. For \(T\ne0\), \(x\mapsto H(T;x)\) is a continuous seminorm on
\(E=V^r/\diag(V)\). Its polar description gives a compact symmetric
convex set \(K_T=\{u\in E^*:u(x)\le H(T;x)\ \forall x\}\) with support function
\(h_{K_T}=H(T;\cdot)\). Indeed the supporting linear functionals of a seminorm
attain its value at each point. Therefore
\[
 K_{T\ox U}=K_T+K_U,\qquad T\le U\ \Longrightarrow\ K_T\subseteq K_U .
\]
Polytopes approximate these bodies in Hausdorff distance, so the first operation
is the continuous extension of the convex-hull operation in Proposition~\ref{th:width}.

\begin{proposition}\label{th:body}
Let \(B=K_{\D_{\{1,\ldots,r\}}(2)}\) and write \(h_2\) for binary entropy,
\(h_2(p)=-p\log_2 p-(1-p)\log_2(1-p)\), with \(0\log_2 0=0\). Then
\[
 K_{T\oplus U}=\conv\!\bigcup_{0\le p\le1}
 \big(pK_T+(1-p)K_U+h_2(p)B\big).
\]
\end{proposition}

\begin{proof} At a placement \(x\), put \(w=h_B(x)=W(\{x_i\})\), \(a=H(T;x)\) and
\(b=H(U;x)\). For \(w>0\), direct-sum additivity at the grouped sites gives
\[
 H(T\oplus U;x)=w\log_2(2^{a/w}+2^{b/w})
    =\max_{0\le p\le1}\{pa+(1-p)b+w h_2(p)\}.
\]
The maximum occurs at \(p=2^{a/w}/(2^{a/w}+2^{b/w})\). For \(w=0\) all prices
are zero. The right side is the support function of the stated body. \end{proof}

For instance, two simple tensors each give the point \(\{0\}\). Their direct
sum gives the body \(B\). The entropy term accounts for the shared choice of block.
\subsection{A rigidity theorem for positive divisors}
To study distances between the divisors, we use the same coefficient ring
with \(V=\RR^D\). Let \(L_a=1-X^at\), writing \(t\) for the series variable
in the remainder of this section. Denote by \(\q_\l\) the operation
replacing every exponent \(a\) by \(\l a\), for \(\l\ge0\).
For \(u\in V\) set \(h_A(u)=\max_{a\in A}\la a,u\ra\), the support function of \(\conv A\).
With \(G\) a standard Gaussian vector in \(V\), define
\[
 D_2(P_A,P_B)^2=\EE\,\big(h_A(G)-h_B(G)\big)^2.
\]
It is a distance after identifying equal convex hulls. The support function can
itself be read from the ghosts, since evaluation \(X^a\mapsto e^{\la u,a\ra}\)
gives \(h_A(u)=\lim_{n\to\infty} n^{-1}\log\sum_{a\in A} e^{n\la u,a\ra}\).

\begin{theorem}[Support functions]\label{th:isotropy}
The pseudometric \(D_2\) is uniquely characterized by
the following properties on these polynomials.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\topsep}{3pt}
\item Its metric quotient is spectral, and \(d(L_a,L_b)=\|a-b\|_2\).
\item Common e\~ne multiplication preserves distance, and common ordinary
multiplication is nonexpansive.
\item Applying \(\q_\l\) to both arguments multiplies distances by
\(\l\). Simultaneous orthogonal changes of the exponent vectors preserve them.
\end{itemize}
In particular the geodesic between \(P\) and \(Q\), modulo zero distance, is
\(\q_{1-t}P\star\q_t Q\), \(0\le t\le1\).
\end{theorem}

\lead{Existence} The support functions for \(\star\), ordinary multiplication
and \(\q_\l\) are respectively \(h_A+h_B\), \(\max(h_A,h_B)\) and
\(\l h_A\). Addition translates, while taking the maximum with a fixed
function is a pointwise contraction. The second moment of
\(\la G,a-b\ra\) is \(\|a-b\|_2^2\). Theorem~1.1 of \cite{T} realizes the
whole real Gaussian \(L^2\) space and thus the indicated subset of it.

The usual mean width \(W(A)=\sqrt{2\pi}\,\EE h_A(G)\) of the original exponent
set is a separate scalar measurement. It satisfies
\[
 W(A+B)=W(A)+W(B),\qquad
 |W(A)-W(B)|\le\sqrt{2\pi}\,D_2(P_A,P_B).
\]
The bound follows by Cauchy--Schwarz. For a translate one has \(W(A+b)=W(A)\)
and \(D_2(P_{A+b},P_A)=\|b\|_2\).

\subsection{A formula for ordinary polynomials with positive roots}
In one dimension one can replace \(X^a\) by \(e^a\). For \(P(t)=\prod_j(1-a_jt)\)
with \(a_j>0\), let \(l_P=\min\log a_j,\ u_P=\max\log a_j\). Then
\[
 D_2(P,Q)^2=\tfrac12(l_P-l_Q)^2+\tfrac12(u_P-u_Q)^2 .
\]
Equivalently the midpoint and half-length of the logarithmic interval form
Euclidean half-plane coordinates. The e\~ne product adds these two coordinates,
and ordinary multiplication takes the interval hull.
\subsection{Proof of the rigidity theorem}
\lead{Removing multiplicities} Dilation by \(2\) fixes \(L_0^2\) and \(L_0\),
so their distance is zero. Common e\~ne multiplication by \(L_a\) shows
\(L_a^2\sim L_a\), where \(\sim\) denotes distance zero. Ordinary multiplication
is nonexpansive, hence all duplicate factors can be removed.

Suppose \(b\) is the average of \(n\ge2\) elements of \(A\), allowing repetition.
Let \(C=A\cup\{b\}\) and let \(R\) consist of all sums of \(n-1\) elements
of \(C\). Then \(C+R=A+R\) as sets. Indeed a sum of \(n\) terms either contains
an element of \(A\), or it is \(nb\), which also has a representation using
only elements of \(A\). Multiplying by \(P_R\) under \(\star\) and using
translation invariance gives \(P_C\sim P_A\). Approximation by rational convex
combinations works since \(d(P_A L_b,P_A L_{b'})\le\|b-b'\|_2\).
Thus multisets with equal convex hulls have distance zero.

\lead{The four-point argument} On the unit sphere let \(\cL\) consist of
differences \(h_A-h_B\). Set \(N(h_A-h_B)=d(P_A,P_B)\). If another pair gives
the same difference, cross-addition gives equal support functions and common
e\~ne translations give the same distance. The triangle inequality and dilation
give a seminorm. Any four differences can be made support functions by adding
one common support function, the sum of their four subtracted terms.
Thus \cite[(4.5)]{T} applies, and \(N^2\) polarizes to a symmetric positive semidefinite
bilinear form \(B_0\) by the four-point argument of Section~\ref{sec:hilbert}.

\lead{The ordinary product fixes the inner product} The space \(\cL\) is a
vector lattice, since maxima of support functions are support functions and
one can add a common support function to turn any finite list of differences
into support functions. For \(f,w\in\cL\) ordinary
contractivity similarly gives
\[
 N\big((f\vee w)-(0\vee w)\big)\le N(f),\qquad \vee=\max .
\]
For \(0\le u\le v\), take \(f=v,\ w=v-u\) to get \(N(u)\le N(v)\). A cube
containing the unit ball has support function at least one, so bounding the
positive and negative parts gives \(N(f)\le C\|f\|_\infty\).
The lattice is uniformly dense in the continuous functions on the sphere.
Indeed linear functions interpolate two prescribed values at non-antipodal
distinct points, and a linear function together with its absolute value suffices
at antipodes. Finite minima and then finite maxima of such interpolants give
uniform approximation by compactness.

The inequality extends by continuity. If \(uv=0\) pointwise, take \(f=u+v\)
and \(w=|v|-|u|\). It gives \(N(u)\le N(u+v)\), also after scaling \(v\),
so \(B_0(u,v)=0\). For continuous \(f\), put \(p_j=(1-|f/\eps-j|)_+\).
These hats sum to one, \(f=\sum j\eps p_j\), and only neighbors overlap.
Consequently
\[
 N(f)^2-B_0\!\left(1,\sum_j(j\eps)^2p_j\right)
 =-\tfrac12\sum_{i,j}\eps^2(i-j)^2 B_0(p_i,p_j)=O_f(\eps).
\]
There are \(O_f(1/\eps)\) adjacent pairs and the \(p_j\) are uniformly bounded.
The hats interpolate \(f^2\) with uniform error \(O(\eps^2)\). Hence \(N(f)^2=B_0(1,f^2)\).
Averaging over the orthogonal group yields \(B_0(1,1)\int f^2\,\dd\s\)
for uniform probability \(\s\). A unit linear function gives \(B_0(1,1)=D\).
Gaussian radial integration now gives \(D_2^2\), as claimed. \hfill\(\square\)

\subsection{A four-factor test}
The parallelogram argument can be read entirely in the e\~ne semiring. For
\(P,Q,R,S\) of Theorem~\ref{th:isotropy} the forced identity is
\[
 d(P\star R,Q\star S)^2+d(P\star S,Q\star R)^2
    =2d(P,Q)^2+2d(R,S)^2 .
\]
The two terms on the left are the squared norms of the sum and the difference
of the support-function differences represented by \((P,Q)\) and \((R,S)\).
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{An exact three-party subrank formula}\label{sec:cap}
The preceding sections place functions at the sites. A different translation
encodes the tensor itself by a split polynomial. For \(a_j,b_j,c_j\ge0\) integers
and \(r_j\ge1\) integers take
\[
 P(t)=\prod_{j=1}^s(1-X^{a_j}Y^{b_j}Z^{c_j}t)^{r_j},\qquad
 g_1(P)=\sum_{j=1}^s r_j X^{a_j}Y^{b_j}Z^{c_j}.
\]
Fix \(q\ge2\) integral. Substitute the three wires \(E_{12}(q),E_{23}(q),E_{31}(q)\)
for \(X,Y,Z\) in \(g_1(P)\). Interpret sums as direct sums at all three parties,
coefficients as copy counts and products as tensor products. Call the resulting
tensor \(T_q(P)\). This construction takes ordinary products of polynomials to
direct sums, and e\~ne products to tensor products.

Write \(Q_{\rm sub}(T)\) for the largest \(r\) for which \(T\) restricts to the
three-party diagonal \(\D(r)\). Supermultiplicativity gives the limit
\(\widetilde Q(T)=\lim_{m\to\infty}Q_{\rm sub}(T^{\ox m})^{1/m}\).

\begin{theorem}[Three-party subrank]\label{th:cap}
For every tensor ground field,
\[
 \widetilde Q(T_q(P))=\capq(P)
 :=\min_{\substack{1\le x,y,z\le q\\xyz=q^2}} g_1(P)(x,y,z) .
\]
Thus a minimum of the first ghost over a two-dimensional surface computes
an asymptotic tensor invariant exactly.
\end{theorem}

\begin{proof} At a spectral point \(F\) write \(d_{ij}=\log_q F(E_{ij}(q))\in[0,1]\).
By \cite[§2.2]{T} the exponent does not depend on the wire dimension. The triangle
restriction of \cite[pp.~24--25]{T} extracts a diagonal of size \(N^{2-o(1)}\) from
three independent \(N\)-dimensional wires. Consequently
\(d_{12}+d_{23}+d_{31}\ge2\). Decrease the coordinates if necessary to give
sum two. Nonnegativity of the coefficients then gives \(F(T_q(P))\ge\capq(P)\).

Conversely, any \(d_1,d_2,d_3\in[0,1]\) of sum two are side lengths of a triangle
of perimeter two. In the nondegenerate case its normalized mean width is one.
By \cite[Thms.~1.1 and 5.3]{T}, there is a spectral point with wire values
\(q^{d_1},q^{d_2},q^{d_3}\). Degenerate triangles follow by approximation.
Hence \(\min_F F(T_q(P))=\capq(P)\).

\par\smallskip\noindent\textit{Why the minimum is attained asymptotically.}
Let \(T=T_q(P)\) and \(c=\min_F F(T)\). The upper bound \(\widetilde Q(T)\le c\)
follows by monotonicity. For positive integers \(a,b\) with \(a<c^b\),
\cite[Lem.~2.2]{T} gives \(\D(a^m)\le\D(K)\ox T^{\ox bm}\)
for one \(K\) and every \(m\). If \(T=T_q(P)\) contains a spanning tree of wires
in one summand or has two nonzero summands, some fixed power supplies
\(\D(K)\). In the first case, project the other factors to scalars and equate the two
tree labels at their common site to produce a shared bit. In the second,
restrict each of two summands to the unit to obtain the same bit. Tensor powers
then provide any fixed number \(K\) of labels. The remaining cases consist of
a single monomial on at most one edge and have \(c=1\) by a cut. Thus when \(c>1\), absorbing the fixed power yields
\(\widetilde Q(T)\ge a^{1/b}\). Let \(a^{1/b}\uparrow c\). For \(c=1\) the
unit diagonal suffices. \end{proof}
\subsection{Frobenius and e\~ne powers}
There are two ways to amplify a split polynomial in Theorem~\ref{th:cap}. Under Witt Frobenius, each monomial parameter is raised to the
\(n\)-th power. Under the \(n\)-th e\~ne power, the first ghost is raised to the
\(n\)-th power. These operations have different effects even on three factors.
\[
 \capq(\Fr_n P)=\min_{\substack{1\le x,y,z\le q\\xyz=q^2}} g_n(P)(x,y,z)
 =\operatorname{cap}_{q^n}(P),\qquad
 \capq(P^{\star n})=\capq(P)^n .
\]
Put \(D=\sum_j r_j\). The inequalities between power sums of \(D\) nonnegative
numbers and the power of their sum give
\[
 \capq(\Fr_n P)\le \capq(P^{\star n})\le D^{n-1}\capq(\Fr_n P).
\]
For two inputs, \(\capq(P\star R)\ge\capq(P)\capq(R)\). Equality holds
precisely when the first ghosts have a common minimizer, by strict positivity
and compactness. For instance \(1-Xt\) and \(1-Yt\) separately have value one.
Their e\~ne product \(1-XYt\) has value \(q\).

\par\smallskip\noindent \textbf{Example.} Let \(P=(1-Xt)(1-Yt)(1-Zt)\). The arithmetic--geometric
mean inequality gives the minimum at \(x=y=z=q^{2/3}\). Hence
\[
 \capq(P)=3q^{2/3},\qquad
 \capq(\Fr_nP)=3q^{2n/3},\qquad
 \capq(P^{\star n})=3^n q^{2n/3}.
\]
For \(q=8\) the direct sum of the three wires has asymptotic subrank \(12\).
Each of the three matrix flattenings has rank \(2q+1=17\). The minimizing
spectral point is the equilateral triangle.

The higher ghosts also recover a convex-geometric limit. Let \(K\) be the
convex hull of the exponent triples of \(g_1(P)\). The largest monomial at
\((q^{d_1},q^{d_2},q^{d_3})\) bounds the sum from below and \(D\) times that
monomial bounds it from above, with repetitions counted. It follows that
\[
 0\le \frac{\log_q\capq(\Fr_n P)}n
    -\min_{\substack{0\le d_i\le1\\\sum d_i=2}}h_K(d)
 \le\frac{\log_q D}{n}.
\]
The three-party restriction in Theorem~\ref{th:cap} is essential to its proof. For more
parties the geometry of the feasible wire evaluations requires additional input.

\Needspace{10\baselineskip}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Adelic comparison and local characters}\label{sec:adelic}

A wire on two sites has a price determined entirely by its rank and the
distance between the sites. If the entries are algebraic numbers, one can
also ask whether an operation consuming this wire has large coefficients
at some place. The main difficulty is to impose a product formula while
allowing different operations at different sites. This is the content of
the first main theorem of \cite{A}. We begin with the part we need.

\subsection{The comparison theorem}
Fix a totally imaginary number field \(K\). At \(v\) above \(v_0\) on \(\QQ\),
use the absolute value extending the usual one and put
\(n_v=[K_v:\QQ_{v_0}]/[K:\QQ]\). Choose one embedding at each complex place.
Then \(\sum_{v\mid\infty} n_v=1\) and
\(\sum_v n_v\log|a|_v=0\) for \(a\in K^\x\).
For a nonzero based tensor \(T\), let \(F_v(T)\) be the Euclidean norm of
its coefficient array at infinity and the maximum absolute value of its
entries elsewhere. Write \(h_{\rm coeff}(T)=\sum_v n_v\log F_v(T)\).
Place the legs in the plane. For a finite nonempty set \(S\) of sites
and \(\l>0\), set
\[
 w=W(S),\qquad w_v=w+\tfrac{\l}{2}\one_{v\mid\infty},\qquad
 s_a(x_i)=a\log\sum_i e^{x_i/a}\quad(a>0),\qquad s_0(x_i)=\max_i x_i.
\]

\begin{theorem}[Adelic comparison, \cite{A}, Thm.~A.1]\label{th:adelic}
There is a global geometric functional \(\mathsf H\) and, for each
\(\l>0\) and \(v\), a translation-invariant probability law \(\m_v\)
on local functionals \(P_v\). The following properties hold.
\begin{enumerate}
\item Both functionals add on tensor products, are finite on nonzero tensors
and take the value \(-\infty\) at zero. They combine direct sums tagged at
every point of \(S\) by \(s_w\) and \(s_{w_v}\), respectively. Moving a
\(q\)-dimensional leg by distance \(a\) changes a finite value by at most
\(a\log q\).
\item The global functional is homogeneous of degree one in the placement,
invariant under nonzero scalar multiplication and monotone under restriction.
Locally \(P_v(c)=\l\log|c|_v\) on scalars. A map at one point of
operator norm at most one cannot increase \(P_v\).
\item For every nonzero \(K\)-tensor,
\begin{equation}\label{eq:adel}
 P_v(T)\le\mathsf H(T)+\l\log F_v(T),\qquad
 \sum_v n_v\big(\EE_{\m_v}P_v(T)-\mathsf H(T)\big)\ge0 .
\end{equation}
If a \(K\)-linear operation \(L\) increases \(\mathsf H\) by at most \(a\)
uniformly, allowing arbitrary extra legs, it increases \(P_v\) by at most
\(a+\l\log\|L\|_v\) in the same sense.
\end{enumerate}
\end{theorem}

Translation invariance here is a property of the law. At fixed sites with
\(w>0\) the functions
\[
 \chi(T)=e^{\mathsf H(T)/w},\qquad \chi_v(T)=e^{P_v(T)/w_v}
\]
are semiring characters. Each gives a Witt vector by taking
\((1-z)^\chi\) or \((1-z)^{\chi_v}\). The global character belongs to the
asymptotic spectrum. A local character usually distinguishes tensors mutually
obtainable by invertible local maps, already because
\(\chi_v(cT)=|c|_v^{\l/w_v}\chi_v(T)\).
Its natural domain is the semiring of based tensors up to local isometry.
For \(w=0\) the global maximum rule precludes this normalization.

There is a further distinction between individual characters and averages.
For a fixed tensor, the difference between \(\EE\chi_v(T^{\ox2})\)
and \((\EE\chi_v(T))^2\) is the variance of \(\chi_v(T)\). Replacing \(P_v\)
by \(\EE P_v\) preserves the product law, but strict convexity of
\(x\mapsto\log(1+e^x)\) gives a strict discrepancy on summing with a unit
whenever the price is nonconstant. Consequently it matters that the local
inequalities in \eqref{eq:adel} precede averaging.

\subsection{A Hilbert distance from the local gaps}
For nonzero tensors define
\[
 b_v(T)=\mathsf H(T)+\l\log F_v(T)-P_v(T),\qquad
 \af(T)=\frac1\l\sum_v n_v\big(\EE P_v(T)-\mathsf H(T)\big).
\]
The subtraction is inside the sum. The two separate series need not converge.
Equation~\eqref{eq:adel} implies
\begin{equation}\label{eq:budget}
 0\le\af(T)\le h_{\rm coeff}(T),\qquad
 \sum_v n_v\EE b_v(T)=\l\big(h_{\rm coeff}(T)-\af(T)\big).
\end{equation}
Both \(\af\) and the gaps are invariant under \(K^\x\)-scaling and
additive on products, using the product formula for the first assertion
about \(\af\).

\begin{proposition}\label{th:gapdist}
On the disjoint union of the local probability spaces give each component
measure \(n_v\m_v\), and denote the resulting measure by \(\m\).
Writing \(b_T(v,P_v)=b_v(T)\), the formula
\[
 d_{\rm gap}(T,U)=\|\sqrt{b_T}-\sqrt{b_U}\|_{L^2(\m)}
\]
defines a spectral distance after quotient by zero distance. Common tensoring
is nonexpansive, and taking the same \(m\)-th tensor power of both arguments
scales the distance by \(\sqrt m\).
\end{proposition}
\begin{proof}
The budget \eqref{eq:budget} gives square integrability. Theorem~\ref{th:geo}
applies to the real \(L^2\) space. Now use \(b_{T\ox R}=b_T+b_R\)
at the same local functional and the inequality
\(|\sqrt{x+a}-\sqrt{y+a}|\le|\sqrt x-\sqrt y|\) for \(x,y,a\ge0\).
\end{proof}
In the notation of Section~\ref{sec:hilbert}, set \(f_T(z)=\exp(-z\sqrt{b_T})\)
pointwise. Only the first ghost can be nonzero. We obtain
\[
 d_{\rm gap}(T,U)^2=-\int\log\big((f_T/f_U)^{\star2}(1)\big)\,\dd\m,
 \qquad f_{T\ox U}^{\star2}= f_T^{\star2} f_U^{\star2}.
\]
This construction measures the loss in the comparison. The distance on
presentations in Section~\ref{sec:pres} measures a relative change of volume.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Local Witt polynomials and recovery}\label{sec:local}

Consider a nonzero rectangular matrix \(M\) of rank \(r\) on two sites at
distance \(w>0\). At a complex place let \(s_{vi}>0\), \(1\le i\le r\), be
the nonzero singular values. At a finite place use the absolute values of
the nonzero diagonal entries in a Smith form over the valuation ring,
clearing a common denominator and then restoring it. The same notation
will apply to a weighted diagonal
\[
 D_S(a)=\sum_{i=1}^r a_i\bigotimes_{x\in S}e_i,\qquad
 |S|\ge2,\quad a_i\in K^\x,\qquad s_{vi}=|a_i|_v
\]
with \(w=W(S)\). All formulas concerning these lists apply in either case.

\begin{proposition}\label{th:local}
The local values on these objects are deterministic. For matrices they are
given by
\[
 \mathsf H(M)=w\log r,\qquad
 L_{v,M}(z)=\prod_{i=1}^r(1-s_{vi}^{\l/w_v}z),\qquad
 P_v(M)=w_v\log g_1(L_{v,M}).
\]
The map \(M\mapsto L_{v,M}\) takes direct sums to ordinary multiplication
and Kronecker products to the e\~ne product. The formulas hold for weighted
diagonals at fixed sites as well.
\end{proposition}
\begin{proof}
Globally every nonzero diagonal entry can be scaled to one. Locally the
unitary matrices in a singular value decomposition and the integral
invertible matrices in a Smith decomposition are isometries, as are their
inverses. Zero padding is reversible by contractions. The direct sum rule
therefore gives \(w_v\log\sum_i s_{vi}^{\l/w_v}\).
The decompositions for a block sum concatenate the two lists. Tensoring the
decompositions gives all pairwise products. The argument for weighted
diagonals uses the same block rules directly.
\end{proof}

All ghosts are now available,
\(g_n(L_{v,M})=\sum_i s_{vi}^{n\l/w_v}\). This lift and the
constant-ghost lift agree on the first ghost. They can differ on every
higher ghost. Witt Frobenius raises the positive parameters to a power.
Matrix composition need not do that to singular values.

\subsection{The gap as an entropy deficit}
At a finite place put \(x_i=s_{vi}/\max_j s_{vj}\). At a complex place put
\(p_i=s_{vi}^2/\sum_j s_{vj}^2\), \(\a=\l/(2w+\l)\).
Then
\begin{equation}\label{eq:gapformula}
 \frac{b_v(M)}w=
 \begin{cases}
  \log r-\log\sum_i x_i^{\l/w}, & v\nmid\infty,\\[2pt]
  \log r-H_\a(p), & v\mid\infty,
 \end{cases}
 \quad H_\a(p)=\frac{\log\sum_i p_i^\a}{1-\a}.
\end{equation}
Indeed \(F_v=\max s_{vi}\) at finite places and \(F_v^2=\sum s_{vi}^2\)
at infinity. Substitution cancels the scale. In the complex case use
\(w_v/w=(1-\a)^{-1}\). In particular the gap vanishes precisely when
the nonzero sizes are all equal. Its upper bound is \(w\log r\).

\begin{theorem}[Recovery from local gaps]\label{th:recover}
For known rank \(r\) and width \(w>0\), the gaps at any \(r-1\) distinct
positive values of \(\l\) at one place determine the unordered nonzero
sizes up to common scaling. For special choices the inverse uses only
exponentials, Newton's identities and polynomial roots.
\end{theorem}
\begin{proof}
Rank one is immediate. At a finite place take \(\l_k=kw\) for
\(1\le k<r\). Then \(r\exp(-b_v/w)=\sum_i x_i^k\). Remove one copy of
the known maximum \(1\) by subtracting one from each sum. These are the
first \(r-1\) power sums of the remaining \(r-1\) numbers. At infinity take
\(\l_k=2wk/(r-k)\). Formula~\eqref{eq:gapformula} gives
\[
 \sum_i(p_i^{1/r})^k=
 \exp\big((1-k/r)(\log r-b_v/w)\big),\qquad 1\le k<r.
\]
The \(r\)-th power sum is one. In either case Newton's identities give all
elementary symmetric functions. At infinity \(\Fr_r\) then recovers the
polynomial with parameters \(p_i\).

For general samples it suffices to show that \(m\) positive numbers are
determined as a multiset by sums of \(m\) distinct positive real powers.
Use \(m=r-1\) after removing one maximum at finite places and \(m=r\)
with the additional exponent one at infinity. Suppose two lists give
the same sums. The difference \(C(t)\) of their counting functions
\(\#\{i:x_i\le t\}\) is integer valued with compact support in
\((0,\infty)\), starts and ends at zero and has total variation at most
\(2m\). Ignoring zero intervals it has at most \(m-1\) sign changes.
Integration by parts gives \(\int C(t)t^{s-1}\,\dd t=0\) for each of the
sample exponents \(s\).

If \(C\ne0\) has \(j\) changes of sign, choose one separating point per
change. A nonzero linear combination of \(j+1\) of the monomials can be
chosen to vanish at the \(j\) points. It has at most \(j\) positive zeros
counting multiplicity, by dividing by the smallest power and applying
Rolle's theorem inductively to the derivative. Its zeros are thus simple
and its sign can be chosen to agree with \(C\) wherever \(C\) is nonzero
apart from endpoints. This contradicts the integral identities.
\end{proof}

At a finite place even a single sufficiently large sample works with exact
real data. For a uniformizer \(\pi\) take \(a=|\pi|_v^{\l/w}<1/r\).
The observed sum is \(\sum_{j\ge0}m_j a^j\), with nonnegative integral
multiplicities summing to \(r\). Its integer part is \(m_0\) since the tail
is at most \(ra<1\). Subtract and divide by \(a\) to continue. This is an
exact reconstruction statement without a stability assertion.

\subsection{A refinement by the top exterior power}
Write \(G_v=(\prod_i s_{vi})^{1/r}\), \(\pi_{vi}=s_{vi}^{\l/w_v}/
\sum_j s_{vj}^{\l/w_v}\) and \(u_r=(1/r,\ldots,1/r)\).
For probability vectors let
\(\KL(p\Vert q)=\sum_i p_i\log(p_i/q_i)\). Put
\[
 J_v=w_v\KL(u_r\Vert\pi_v)
 =w_v\log\left(\frac1r\sum_i(s_{vi}/G_v)^{\l/w_v}\right).
\]
For a matrix, the top nonzero exterior power has rank one and
\(F_v(\bigwedge^r M)=\prod_i s_{vi}\). This follows by applying the same
two local decompositions to exterior powers, or by taking maximal minors.
Adding \(b_v\) and \(J_v\) cancels the log power sum and gives
\begin{equation}\label{eq:decomp}
 \sum_v n_v(b_v+J_v)=\l\left(h_{\rm coeff}(M)
 -\frac1r h_{\rm coeff}(\textstyle\bigwedge^r M)-\frac12\log r\right).
\end{equation}
The two terms on the left are nonnegative. At all but finitely many places
the nonzero sizes are units. In particular the right side is independent
of the placement, even though its two contributions depend on \(w\).

For \(s>0\) extend \(g_s(L_{v,M})\) by positive real powers of the parameters.
Define
\[
 h_s(M)=\frac1{s\l}\sum_v n_v w_v\log\frac{g_s(L_{v,M})}{r}.
\]
These functions are additive under Kronecker products. By the power mean
inequality they increase weakly from \(h_{\rm coeff}(\bigwedge^r M)/r\)
at \(s=0\) to \(\sum_v n_v\log\max_i s_{vi}\) at \(s=\infty\).
In particular \(\af(M)=\frac12\log r+h_1(M)\). Thus the comparison is
one member of an entire family computed by the same local polynomials.

\begin{example}
Let \(M=\diag(1,p^m)\) with \(p\) prime, \(m\ge1\), \(a=m\log p\) and
\(w'=w+\l/2\). The only possible nonzero gaps are
\[
 \begin{aligned}
 b_{v\mid p}&=w\log2-w\log(1+e^{-\l a/w}),\\
 b_{v\mid\infty}&=w\log2+\tfrac{\l}{2}\log(1+e^{-2a})
                    -w'\log(1+e^{-\l a/w'}).
 \end{aligned}
\]
For fixed \(w,\l\) their weighted sum tends to \(2w\log 2\) as
\(m\to\infty\). The global rank remains two throughout. The finite
contribution detects the unequal elementary divisors.
\end{example}

\Needspace{12\baselineskip}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Arithmetic heights of e\~ne products}\label{sec:height}

We next pass from local measurements of a single matrix to invariants of
a polynomial itself. Here and below a polynomial is called effective if its
divisor in the e\~ne convention has nonnegative integral multiplicities.
Take a nonconstant effective
\(P(z)=\prod_{i=1}^d(1-\a_i z)\) with \(\a_i\in\overline\QQ^\x\).
Work over a totally imaginary splitting field. We use two heights,
\[
 \projheight([\a])=\sum_v n_v\log\max_i|\a_i|_v,\qquad
 h_{\rm coeff}(\a)=\sum_v n_v\log F_v(\a).
\]
They are projective heights of the list of reciprocal zeros. The second
applies the coefficient norm to the \emph{list} of reciprocal zeros.
The product formula and the sum of the local degrees above each place
give scaling invariance and independence of the field \cite{BG}.

\subsection{An additive height depending on the placement}
Set \(t=w/\l>0\), \(c_v=t+\one_{v\mid\infty}/2\) and
\(\ell_{iv}=\log|\a_i|_v\). Consider
\begin{equation}\label{eq:Et}
 E_t(P)=\sum_v n_v c_v\log\left(\frac1d\sum_i e^{\ell_{iv}/c_v}\right)
 =\af(D_S(\a))-\tfrac12\log d .
\end{equation}
The equality follows from Proposition~\ref{th:local}. At a finite place where all parameters are units, the summand vanishes.
Hence only finitely many places contribute.

\begin{proposition}\label{th:Et}
The function \(E_t\) is independent of the splitting field, invariant under
\(P(z)\mapsto P(az)\) for \(a\in\overline\QQ^\x\), and satisfies
\[
 E_t(P\star R)=E_t(P)+E_t(R),\qquad 0\le E_t(P)\le\projheight([\a]).
\]
It vanishes exactly when all ratios \(\a_i/\a_j\) are roots of unity.
It is decreasing in the weak sense and convex in \(t\), with
\[
 E_{0+}(P)=h_{\rm coeff}(\a)-\tfrac12\log d,\qquad
 \lim_{t\to\infty}2tE_t(P)=\sum_v n_v\Var_{u_d}(\ell_{iv}).
\]
\end{proposition}
\begin{proof}
Field and scale invariance follow as for projective height. Pairwise products
factor the normalized sums in \eqref{eq:Et}. The scaled log of the exponential average at each
place lies between the arithmetic mean of the logarithms and their maximum.
The means sum to zero. Strict convexity of the exponential forces equality
at the lower end exactly when all local absolute values coincide at each
place. Each ratio is then an algebraic unit whose conjugates have modulus
one. Its positive powers have bounded degree and their monic minimal
polynomials have bounded integer coefficients. Two powers must coincide.
The converse is immediate.

Let \(\rho_{iv}=e^{\ell_{iv}/c_v}/\sum_j e^{\ell_{jv}/c_v}\). Differentiation
of the finite sum gives
\[
 E_t'=-\sum_v n_v\KL(\rho_v\Vert u_d),\qquad
 E_t''=\sum_v n_v\,\frac{\Var_{\rho_v}(\ell_{iv})}{c_v^3}.
\]
As \(t\downarrow0\) the finite-place contribution tends to a maximum while
the complex contribution retains the exponent two. As \(t\to\infty\),
expansion at \(1/c_v=0\) gives the mean plus the variance divided by
\(2c_v\), up to \(O_P(c_v^{-2})\). Sum and use the product formula.
\end{proof}
For these diagonals the comparison budget is exactly
\(\sum_v n_v b_v/\l=E_{0+}(P)-E_t(P)\).
It records the change in height caused by separating the sites.

\subsection{Projective height as a sum of wire lengths}
Here is a geometric interpretation of the upper bound in
Proposition~\ref{th:Et}. Center the list separately at each place by its
mean \(\bar\ell_v=d^{-1}\sum_i\ell_{iv}\) and put
\[
 a_v(P)=\bar\ell_v-\min_i\ell_{iv},\qquad
 b_v(P)=\max_i\ell_{iv}-\bar\ell_v,\qquad
 I_v(P)=[-a_v(P),b_v(P)] .
\]
In this subsection \(b_v(P)\) denotes an endpoint, distinct from the
comparison gap \(b_v(M)\) of Section~\ref{sec:local}. The endpoints use
both multiplicities and extrema. The product formula gives
\[
 \projheight([\a])=\sum_v n_v b_v(P),\qquad
 \projheight([\a^{-1}])=\sum_v n_v a_v(P).
\]
Each summand in the first identity is the price, in the binary units of
Theorem~\ref{th:geo}, of one wire from \(0\) to \(n_v b_v(P)\) on a line.
Only finitely many of the wires have positive length. Their independent
product has price \(\projheight([\a])\). The sum of both heights is
\(\sum_v n_v W(I_v(P))\).

\begin{proposition}\label{th:interval}
On nonconstant effective divisors the formula
\[
 d_{\rm ar}(P,R)^2=\frac12\sum_v n_v
 \left((a_v(P)-a_v(R))^2+(b_v(P)-b_v(R))^2\right)
\]
defines a field-independent pseudometric. It is invariant under separate
rescalings of the parameters of either input. Its metric quotient is
spectral, common e\~ne multiplication is isometric, and \(\Fr_m\) and the
\(m\)-th e\~ne power both dilate distances by \(m\).
\end{proposition}
\begin{proof}
At a fixed place use the polynomial with parameters
\(\exp(\ell_{iv}-\bar\ell_v)\). Its logarithmic interval is \(I_v(P)\),
so the summand before weighting is precisely the square of the metric
in Theorem~\ref{th:isotropy}. Field extension replicates each pair of
endpoints with total weight unchanged. On any common field we have an
embedding of the quotient into a weighted real Hilbert space. For the
union over fields one can use the inner product obtained by summing
the endpoint dot products with weights \(n_v/2\) in any common field.
Every finite Gram matrix is positive semidefinite since one field suffices
for finitely many lists. Completion gives a single Hilbert space.
Centering removes common scalar shifts. A product list adds the means
and the extrema of the two log lists. This proves interval addition
under \(\star\), and the last assertions follow from dilation of the log
parameters and from repeated addition.
\end{proof}

This quotient loses compatibility with Witt addition. For a prime \(p\),
\(L_1\) and \(L_p\) both give the zero interval everywhere. After ordinary
multiplication by \(L_1\), the first still does, whereas \(L_1L_p\) has
interval \([-\frac12\log p,\frac12\log p]\) at infinity and above \(p\).
Thus the two products are at distance \((\log p)/\sqrt2\).
This example also gives \(\projheight([1:p])=\log p\), half from infinity
and half from the places above \(p\) in the centered wire formula.

\subsection{A projective height from consecutive ghosts}
One ghost alone can vanish by cancellation. A fixed number of consecutive
ghosts avoids this obstruction, even for signed divisors. We write
\(D(B)\) for the diagonal matrix with diagonal list \(B\), keeping zero
entries when present.

\begin{theorem}[Consecutive ghosts]\label{th:window}
Let \(P=\prod_{i=1}^r(1-\b_i z)^{m_i}\) have distinct nonzero algebraic
parameters and nonzero integer multiplicities, with \(r\ge1\). For \(N\ge1\)
put \(B_N=(g_N(P),\ldots,g_{N+r-1}(P))\). Then \(B_N\ne0\) and
\begin{align}
 \projheight([B_N])&=N\projheight([\b])+O_P(1),\label{eq:maxwindow}\\
 \af(D(B_N))&=N\projheight([\b])+O_{P,K,w,\l}(N/\log N)
                    \quad(N\to\infty).\label{eq:awindow}
\end{align}
For the second formula use a fixed number field as above and two fixed sites
at distance \(w>0\).
\end{theorem}
\begin{proof}
In column notation write
\[
 B_N=V\diag(m_1,\ldots,m_r)(\b_i^N)_{i=1}^r,\qquad
 V_{ji}=\b_i^{j-1}\quad(1\le j,i\le r).
\]
The Vandermonde matrix is invertible. The local operator norms of this
fixed change of coordinates and its inverse bound the change in projective
height by a constant, since both are integral isometries away from finitely
many places. This proves \eqref{eq:maxwindow}.

Remove the zero entries of the list at the given \(N\), leaving
\(q\) entries \(x_j\), \(1\le q\le r\). The rank of the diagonal is \(q\).
By \eqref{eq:Et}, the difference between \(\projheight([B_N])\) and
\(\af(D(B_N))-\frac12\log q\) is a sum of local deficits, each between
zero and \(c_v\log q\) before weighting. At a finite place where all
\(x_j\) are units, this deficit vanishes. We bound the total weight of
the remaining places.

Each \(x_j\) has \(\projheight([1:x_j])=O_P(N)\) by the power-sum expression,
using the triangle inequality at infinity and its strong form elsewhere.
For any \(x\in K^\x\) and \(N>1\), putting \(D=[K:\QQ]\) gives
\[
 \sum_{\substack{v\nmid\infty\\|x|_v\ne1}}n_v
 \le \sqrt N+\frac{4D}{\log N}\projheight([1:x]).
\]
Indeed primes at most \(\sqrt N\) account for at most \(\sqrt N\) in
weight. Above a larger prime a nonzero \(|\log|x|_v|\) is at least
\((\log N)/(2D)\) by the ramification bound. The sum of the absolute
logarithms with weights is \(2\projheight([1:x])\) by the product formula.
Summing over at most \(r\) nonzero entries proves \eqref{eq:awindow}.
\end{proof}

For effective \(P,R\), the slope in \eqref{eq:maxwindow} is additive under
\(\star\), since the maximum of the pairwise products factors at every
place. Repetitions have no effect. Signed cancellation can destroy this
property. For example, take \(P=(1-z)/(1+z)\) and
\(R=(1-pz)(1+pz)(1-z)\) for a prime \(p\). Then \(P\star R=P\), although
the height of the parameter list of \(R\) is \(\log p\).
The theorem also shows why the height is projective. With a single
parameter it is zero even when the single power sum grows exponentially
at a chosen embedding. Adjoining a coordinate \(1\) to \(B_N\) gives
the affine height formula by the block change of basis \(1\oplus V\diag(m_i)\).

\subsection{What matrix powers retain}
If \(P=D_M\), the preceding theorem uses consecutive traces of powers of
\(M\). There is a second way to see the same slope by applying the adelic
functional directly to a matrix power.

\begin{theorem}[Jordan correction]\label{th:jordan}
Let \(M\in\GL_d(K)\), enlarging \(K\) at the outset so that all
eigenvalues belong to it. Write \(\b\) for the list of distinct
eigenvalues. At each complex place let \(k_v\) be the largest Jordan block
size among eigenvalues of maximal absolute value at that place. For fixed
\(w,\l>0\), ordinary composition powers satisfy
\[
 \af(M^N)=N\projheight([\b])+\g(M)\log N+O(1),\qquad
 \g(M)=\sum_{v\mid\infty}n_v(k_v-1).
\]
Both coefficients add under Kronecker products.
\end{theorem}
\begin{proof}
Outside a fixed finite set of finite places \(M,M^{-1}\) are integral,
so all local sizes of every power equal one. On the remaining places
Proposition~\ref{th:local} bounds \(P_v(M^N)-\l\log\|M^N\|_{{\rm op},v}\)
between zero and \(w_v\log d\). Pass to Jordan form at bounded cost in log
norm. With \(\rho_v=\max_i|\b_i|_v\), a block of size \(k\) has entries
on superdiagonal \(j\) equal to \(\binom Nj\b_i^{N-j}\) for \(0\le j<k\).
At infinity the largest modulus blocks contribute order
\(\rho_v^N N^{k_v-1}\). The smaller moduli give exponentially smaller terms
even after a fixed polynomial factor. At finite places the binomial
coefficients have absolute value at most one, and a diagonal entry gives
the matching lower bound of order \(\rho_v^N\). Summing proves the formula.
Finally \((M\ox L)^N=M^N\ox L^N\), so additivity follows by
comparing the two asymptotic expansions.
\end{proof}

The identity \(I_2\) and the matrix
\(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\) give the
same e\~ne polynomial \((1-z)^2\) and all the same trace ghosts.
Their logarithmic coefficients are respectively zero and one. This
distinguishes a property of the endomorphism that the entire rational
Witt vector forgets. Theorem~\ref{th:window} recovers the leading slope
for both matrices.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Volumes, relative laws and intervals}\label{sec:pres}

The second part of the adelic comparison uses a metric on presentations of
a vector space. Three features of the construction have direct descriptions
in the Witt ring. They concern the first variation of a dimension, the
distribution of relative shifts and the endpoints of an interval.

\subsection{A first-order Witt vector for normalized volume}
At a complex place fix \(B\) and \(\l=B^{-1/2}\). In the terminology of
\cite[§B1]{A}, a generator \(T\) has \(d\) independent rows on a register
at a hub \((h,0)\), and its other legs lie at a fixed nonempty set of points
\((0,t_i/\sqrt B)\), called the cloud. The horizontal limit comes first.
Write
\[
 \n(T)=\lim_{h\to\infty}\big(P_v(T)-(h+\l/2)\log d\big),\qquad
 \o=\frac{\max_i t_i-\min_i t_i}{2\sqrt B}.
\]
Full row rank makes this limit finite. Lemma B.2 of \cite{A} gives
\[
 \n(gT)=\n(T)+\frac{\l}{d}\log|\det g|,\qquad
 \n\Big(\bigoplus_i T_i\Big)=\sum_i p_i\n(T_i)+\o H(p),
\]
where \(g\) acts invertibly on the register, \(d=\sum d_i\), \(p_i=d_i/d\)
and \(H(p)=-\sum p_i\log p_i\). All tags occur at the hub and at every
cloud point. The factor \(\o\) is the constant term in the expansion
of the half-perimeter of the hull of the hub and cloud. Product additivity
of \(\n\) follows directly from the definition.

\begin{proposition}\label{th:dual}
On this fixed cloud set \(a(T)=\n(T)-\o\log d\). In the e\~ne ring over
the dual numbers \(A=\RR[\e]/(\e^2)\), the assignment
\[
 \Pi_T(z)=\big(1-(1+\e a(T))z\big)^d,\qquad
 g_n(\Pi_T)=d\big(1+n\e a(T)\big)
\]
respects direct sums and tensor products. Its first ghost recovers \(d\)
and \(\n(T)\). Under \(g\) the coefficient of \(\e\) in the
\(n\)-th ghost increases by \(n\l\log|\det g|\).
\end{proposition}
\begin{proof}
Since \(H(p)=\log d-\sum_i p_i\log d_i\), the corrected total \(da(T)\)
adds on tagged sums. The corrected per-row value \(a(T)\) adds on products
and dimensions multiply. These give the required sum and product identities
on all ghosts since \(\e^2=0\). Ghosts are injective over \(A\).
The last assertion follows from the determinant rule.
\end{proof}
For instance \(\Pi_T=(1-z)^d(1-\e da(T)z/(1-z))\).
The entropy in the direct sum rule is exactly the correction needed to
turn the infinitesimal coefficient into an additive invariant.

\subsection{Encoding a relative law}
Pass now to the ultralimit in \(B\) in the setup of \cite[§§B2--B3]{A}.
A presentation allows linear constraints and outputs on the registers of
generators. Adjoining two alternatives on the same output gives a join
\(A\vee C\), and a shift \(C[s]\) adds \(s\) to its normalized volume.
For bounded presentations the function
\[
 F_{AC}(s)=\n(A\vee C[-s])-\n(A)=\EE(X_{AC}-s)_+
\]
determines a probability law. Indeed the left side is convex and decreasing,
has slopes in \([-1,0]\), is zero for large positive \(s\) and equals
\(\n(C)-\n(A)-s\) for large negative \(s\). Its negative right derivative
is the upper tail. In particular
\[
 \EE X_{AC}=\n(C)-\n(A),\qquad
 d(A,C)^2=\EE X_{AC}^2=2\int_0^\infty(F_{AC}(s)+F_{CA}(s))\,\dd s.
\]
The nontrivial metric and CAT(0) assertions are Lemma B.5 and Theorem B.7
of \cite{A}. The relative laws extend to the metric completion.

For example, write \(O\) for the identity wire at temperature zero. For
\(O,gO\) the finite-\(B\) expression at threshold \(s\) is
\[
 \frac{\l}{2d}\log\det(I+e^{-2s/\l}gg^*)
 =\frac{\l}{2d}\sum_i\log\big(1+e^{2(\l\log\s_i(g)-s)/\l}\big).
\]
Its difference from the empirical average of
\((\l\log\s_i(g)-s)_+\) is in \([0,\l\log2/2]\).
The determinant is \(D_{gg^*}(-e^{-2s/\l})\). For a Kronecker product
of row maps the determinant polynomials combine by \(\star\). Under the
uniform second moment bound of \cite[§B3]{A} this gives the weak ultralimit
law of the scaled log singular values. Equality of second moments under
weak convergence would require further control of their tails.

For any real law \(X\) of finite second moment define a Witt vector over
the complex-valued \(C^2\) functions of a real variable \(u\) by
\[
 \cL_X(u,z)=\exp\left(-\sum_{n\ge1}\EE(e^{inuX})\,\frac{z^n}{n}\right).
\]
The first ghost is the characteristic function, so it determines the law.
For independent \(X,Y\), and for the relative law above, respectively,
\begin{equation}\label{eq:law}
 \cL_{X+Y}=\cL_X\star\cL_Y,\qquad
 d(A,C)^2=-\left.\bd_u^2 g_1(\cL_{X_{AC}})\right|_{u=0}.
\end{equation}
These identities follow by multiplication of characteristic functions
and differentiation under the expectation. Independence is essential to
the first argument.

In particular, the tensor product theorem for presentations has a different
logical scope. For the small spaces of \cite[§§B4--B5]{A}, obtained from
products of identity wires by constraints, outputs and completion, Theorem
B.12 gives a common Hilbert-valued center \(\cen\). Write
\(\d_1=\cen(A')-\cen(A)\), \(\d_2=\cen(C')-\cen(C)\).
Then
\[
 d(A\ox C,A'\ox C')^2
 =d(A,A')^2+d(C,C')^2+2\la\d_1,\d_2\ra .
\]
On centered points the second moments add. This does not by itself
identify the full law of the product with an independent convolution.

\subsection{An exact match of interval metrics}
Take \(K\) containing \(\sqrt2\), fixed in the \(B\)-limit. Let \(d=2^m\),
\(c=\lim_{\cU}(\log d)/B<\infty\), where \(\cU\) is the fixed nonprincipal
ultrafilter. Use the local functionals chosen in \cite[§B10, Thm.~B.13]{A}.
The presentation \(Q(t)\) is a wire from the hub to temperature \(t\).
For \(b\le t\), take a shared label at the hub, at both endpoints of
\([b,t]\) and at a bounded number of intermediate temperatures. Shift it
by \(-(t-b)\log d/(2\sqrt B)\) to volume zero. The resulting template
\(R(b,t)\) is independent of the intermediate temperatures in the limit.

Put \(P_{b,t}(z)=(1-e^b z)(1-e^t z)\). Theorem B.13 and the one-dimensional
formula of Section~\ref{sec:div} give the exact identity
\[
 d(R(b,t),R(b',t'))^2
 =\tfrac c2\big((b-b')^2+(t-t')^2\big)=cD_2(P_{b,t},P_{b',t'})^2.
\]
Thus for \(c>0\) the interval quotient, scaled by \(\sqrt c\), is isometric
to this family. For \(c=0\) it collapses. Under e\~ne multiplication the
interval endpoints add. Tensoring separate registers retains two intervals,
and the apartment formula in \cite{A} adds their squared distances.
For example two unit translations give squared displacement \(4c\) after
adding the endpoints and \(2c\) on two separate registers.

For the wires \(Q(t)=R(t,t)\) the same theorem gives a Gaussian relative
law \(X\) from \(Q(t)\) to \(Q(t')\). In the notation of \eqref{eq:law},
\[
 g_n(\cL_X)(u)=\exp\big(-n^2u^2 c(t-t')^2/2\big).
\]
The Gaussian example makes visible both the square in the metric and the
multiplicative form of the ghost of a convolution.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Hodge filtrations and arithmetic transport}\label{sec:hodge}

\subsection{A polynomial for the relative position of two flags}
For a complex bigrading \(V=\bigoplus V^{p,q}\), write
\[
 P_V(z;u,v)=\prod_{p,q}(1-zu^p v^q)^{\dim V^{p,q}}
 \quad\text{over }\ZZ[u^{\pm1},v^{\pm1}].
\]
This construction applies to the Hodge decomposition of a pure Hodge
structure. The first ghost is the usual unsigned Hodge polynomial.
Direct sums multiply series and tensor products give e\~ne products by the
rule for adding bidegrees. The same algebra keeps track of two finite
exhaustive separated decreasing integer filtrations \(F,G\) on one space.
Define
\[
 m_{pq}=\dim\frac{F^p\cap G^q}
 {(F^{p+1}\cap G^q)+(F^p\cap G^{q+1})},\qquad
 R_{F,G}(z;u)=\prod_{p,q}(1-zu^{p-q})^{m_{pq}} .
\]
A common adapted basis exists. One can choose lifts in each intersection
of bases of the indicated quotients, in descending order of the indices.
Induction shows that the lifts span each intersection. The counts telescope
by inclusion-exclusion to the dimension of that intersection, so they are
a basis there. Thus \(m_{pq}\) counts basis elements with the two assigned
indices. Specializing the two variables of the corresponding bigrading to
\(u,u^{-1}\) gives \(R_{F,G}\). This specialization forgets the common
position of the indices.

\begin{proposition}\label{th:flag}
The polynomial \(R\) takes direct sums of pairs of flags to ordinary products
and filtered tensor products of pairs to e\~ne products. For the single
descending flag in the signal units of \cite[§G10, Lem.~G.13]{A}, assuming
a common adapted frame is conditioned in that construction,
\begin{equation}\label{eq:flagprice}
 d_+(F,G)^2=\sum_{p,q}|p-q|m_{pq}
 =\frac1n\sum_{j\in\ZZ}|j|\,[u^j]\,g_n(R_{F,G}),\qquad n\ge1.
\end{equation}
Here the grid contains all indices in use. The frame hypothesis holds
for a fixed pair in a fixed finite-dimensional space.
\end{proposition}
\begin{proof}
Concatenate the adapted bases for a sum. For tensor products use the
product basis with indices \(p+p',q+q'\), since the degree-\(a\) step of
the tensor filtration is the sum of steps with total index at least \(a\).
This gives the first two assertions. In a common conditioned frame, each
coordinate changing from \(p\) to \(q\) contributes \(|p-q|\) to squared
distance by saturation along the grid in \cite[§G10]{A}. The independent
coordinate contributions add. The last identity follows by extracting
coefficients of \(\sum_{p,q}m_{pq}u^{n(p-q)}\).
\end{proof}

Here conditioning means the changes of frame and their inverses remain
bounded in the limiting calculation. For a real conditioned transformation
of conjugate flags the full squared displacement is twice the plus
contribution by Lemma G.13. For example a unit shear from a vector of index
\(p\) to one of index \(q<p\) exchanges the two indices in an adapted frame.
In dimension \(d\) its polynomial is
\[
 (1-z)^{d-2}(1-zu^{p-q})(1-zu^{q-p}),
\]
giving squared plus displacement \(2(p-q)\).

\subsection{Recovering multiplicities by shifts}
Write \(m_j=\sum_{p-q=j}m_{pq}\) and \(G[s]^a=G^{a-s}\).
As a finite flag calculation, the shifted cost is
\[
 D(s)=\sum_j |j-s|m_j,\qquad
 m_s=\tfrac12\big(D(s+1)-2D(s)+D(s-1)\big).
\]
This follows by taking the second difference of the absolute value on
the integers. Hence shifted costs in a sufficiently large grid reconstruct
\(R_{F,G}\), while one cost usually does not. For example the lists
\((-1,-1,1,1)\) and \((-2,0,0,2)\) both have cost four at zero
and have different multiplicities at zero.

For two pairs of flags with normalized multiplicity laws \(J_1,J_2\), the
normalized multiplicity law of the filtered tensor product is that of an
independent sum. Consequently its cost divided by its dimension is
\(\EE|J_1+J_2|\le\EE|J_1|+\EE|J_2|\). This is one place where e\~ne multiplication
gives the entire distribution and the observed scalar is subadditive.
For opposite pure shifts the scalar can cancel completely.

\subsection{Conditional entropy in ghost coordinates}
Let \(U\) be a finite-valued random variable with nonzero probabilities
\(p_a\). Put \(P_U=\prod_a(1-p_a z)\) and \(g_s(P_U)=\sum_a p_a^s\)
for real \(s>0\). The following functional uses only the integer ghosts,
with the inner finite sum grouped as indicated,
\begin{equation}\label{eq:entropy}
 \cS(P_U)=-\left.\bd_s g_s(P_U)\right|_{s=1}
 =\sum_{m\ge1}\frac1m\sum_{j=0}^m(-1)^j\binom mj g_{j+1}(P_U)=H(U).
\end{equation}
Indeed the inner sum is \(\sum_a p_a(1-p_a)^m\). Summing the logarithmic
series proves the formula. Independence gives \(P_{(U,V)}=P_U\star P_V\)
and adds the entropies. Without independence one still has
\[
 H(V\mid U)=\cS(P_{(U,V)})-\cS(P_U).
\]
In particular a joint law is needed. Two identical fair bits and two
independent fair bits have the same marginals and different conditional
entropies.

\subsection{The transport statement in these coordinates}
We spell out the scope of the final application. Use \emph{all} hypotheses
of \cite[§§H1a--H1c, Thm.~H.1]{A}, including its fixed spread, compact
charts, arithmetic dyadic systems and generating assumptions on integral
Hodge vectors and covectors. The blocks are the specified weight-zero
polarized integral variations on punctured lines, with the allowed constant
blocks. The arcs and markings, the bounded list of inertia-commuting
transported tests and the choices of band are those of that theorem.
In particular \(k\to\infty\), \(r=\log k\), the arc radius is \(e^{-S}\)
with \(k^{7/10}\le S\le Ck\), and the dyadic band has \(O(r)\) positions.
For embedding packets of mass at least \(\d\) the hypothesis includes
\[
 1+\log k+h_b+A=o(\d S),\qquad
 A=\sum_v n_v a_v,\qquad \log^+|u_j|_v\le j a_v
\]
for the base height \(h_b\) and simultaneous arc coefficient bounds.
These displayed inequalities alone do not suffice for the theorem.

For each \(k\) one can choose an embedding from each packet, together with
the specified thermal data, grid and phase on each side, simultaneously
for the list of tests. For each test \(g\), the squared signal displacements
of the resulting states \(y\) have a common limit \(L_g\) along the prescribed
ultrafilter. On the reference side let the labels \(\ell\) be jointly
uniform and let \(E\) read the upper digits on block wires. Put
\((gE)(\ell)=E(g^{\mathsf t}\ell)\). Theorem H.1(1)--(2) and
\eqref{eq:entropy} give the precise Witt formulation of its lower bound,
\begin{equation}\label{eq:transport}
 L_g\ \ge\ 2\lim_{\cU}
 \frac{\cS(P_{(E,gE)})-\cS(P_E)}{\log k}.
\end{equation}
The polynomials inside the limit are formed at each finite scale. No
interchange of the series in \eqref{eq:entropy} with this limit is needed.

This argument transfers the entropy bound verbatim to ghosts. The stronger
reconstruction by shifts above would require additional admissible tests
and conditioned frames. The transport result compares limiting squared
displacements. It does not assert equality of Hodge polynomials, relative
flag divisors or joint probability laws at the two embeddings.

\clearpage
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Conclusions and open questions}\label{sec:end}

\subsection{One matrix viewed in the four theories}
Let \(p\) be prime and \(M=\diag(1,p)\). The different formulas in this
paper can all be applied to this one array. With \(A=\log p\), let
\(w>0\) be the separation of its two legs and \(w'=w+\l/2\).

\smallskip
\begin{center}\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Structure on \(M\)& Resulting invariant\\
\midrule
Endomorphism & \(D_M=(1-z)(1-pz)\), \(\quad g_n=1+p^n\)\\
Two-party restriction & \(\P_M=(1-z)^2\), \(\quad g_n=2\)\\
Euclidean placement & \(H(M)=w\log_2 2=w\)\\
Adelic placement & \(\mathsf H(M)=w\log2\)\\
Local polynomial at infinity & \((1-z)(1-p^{\l/w'}z)\)\\
Local polynomial above \(p\) & \((1-z)(1-p^{-\l/w}z)\)\\
Local polynomial above other primes & \((1-z)^2\)\\
Centered logarithmic intervals & \([-A/2,A/2]\) at infinity and above \(p\), zero elsewhere\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip

Two different squares of the first polynomial illustrate the distinction
between ordinary powers of a map and powers of a tensor,
\[
 \Fr_2D_M=(1-z)(1-p^2z),\qquad
 D_M^{\star2}=(1-z)(1-pz)^2(1-p^2z).
\]
Their degrees distinguish the two ranks. Their projective parameter heights
both equal \(2\log p\), because the extreme local logarithms double either
way. In this example the height can even be read off from an elementary
greatest common divisor calculation. For \(a_N=1+p^N\),
\[
 \projheight([a_N:a_{N+1}])
 =\log(1+p^{N+1})-\log\gcd(a_N,a_{N+1}).
\]
The gcd divides \(p-1\) since \(p a_N-a_{N+1}=p-1\). This gives the slope
\(\log p\) from Theorem~\ref{th:window} directly.

\subsection{What remains open}

The full family of monotone characters determines the asymptotic restriction order.
Rationality forces this construction down to a single cut. Functions used
as sites instead admit both a Dirichlet metric on logarithms and a metric
on support functions. Finally, based tensors retain local coefficient sizes.
Their comparison gaps recover normalized lists in the matrix case, and
their adelic growth detects data beyond a determinant.

The proofs suggest three further questions.
\begin{enumerate}
\item For more than three parties, which wire exponent vectors are minimal
under coordinatewise order? Describing this set would extend the minimization
in Theorem~\ref{th:cap} to more variables.
\item How accurately can the reconstruction in Theorem~\ref{th:recover} be
performed with noisy gaps? Near coincident parameters the power-sum Jacobian
has a small Vandermonde factor. Uniform estimates should distinguish recovery
of coefficients from recovery of individual roots.
\item Which families of arithmetic tests can realize shifts of one filtration
while retaining the simultaneous comparison hypotheses? A family with
controlled frames and all required shifts would let second differences
recover relative multiplicities from the corresponding exact costs.
\end{enumerate}

\clearpage
\begingroup
\normalsize
\renewcommand{\refname}{References}

\endgroup


\begin{thebibliography}{PMH}
\setlength{\itemsep}{7pt}
\bibitem[A]{A} OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026/paper.pdf}{Adelic comparison for tensors and Hodge filtrations}.
OpenAI Math Release preprint, 11 December 2026 edition,
\href{https://github.com/openai/math}{\texttt{github.com/openai/math}}.

\bibitem[T]{T} OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{Euclidean geometry in the asymptotic spectrum of tensors}.
OpenAI Math Release preprint, 24 November 2026 edition,
\href{https://github.com/openai/math}{\texttt{github.com/openai/math}}.

\bibitem[AF]{AF} J. Arazy and S. D. Fisher.
\href{https://doi.org/10.1215/ijm/1256045634}{The uniqueness of the Dirichlet space among M\"obius-invariant Hilbert spaces}.
\emph{Illinois J. Math.} \textbf{29} (1985), 449--462.

\bibitem[Alm]{Alm} G. Almkvist.
The Grothendieck ring of the category of endomorphisms.
\emph{J. Algebra} \textbf{28} (1974), 375--388.

\bibitem[BG]{BG} E. Bombieri and W. Gubler.
\emph{Heights in Diophantine Geometry}.
New Mathematical Monographs 4, Cambridge University Press, 2006.

\bibitem[BPR]{BPR} D. Barsky, R. P\'erez-Marco and J.-P. Ramis.
\href{https://arxiv.org/abs/2606.01395}{A natural e\~ne product construction of the Big Witt ring}.
Preprint, arXiv:2606.01395 (2026).

\bibitem[Len]{Len} H. W. Lenstra, Jr.
\href{https://doi.org/10.1007/s40879-018-0294-1}{Construction of the ring of Witt vectors}.
\emph{Eur. J. Math.} \textbf{5} (2019), 1234--1241.

\bibitem[PMH]{PMH} R. P\'erez-Marco.
\href{https://arxiv.org/abs/1707.01770v2}{Notes on the Riemann Hypothesis}.
Preprint, arXiv:1707.01770 (2017), 55 pp.

\bibitem[PM]{PM} R. P\'erez-Marco.
\href{https://arxiv.org/abs/1911.09140}{The e\~ne product over a commutative ring}.
Preprint, arXiv:1911.09140 (2019).

\bibitem[Ram]{Ram} N. Ramachandran.
\href{https://arxiv.org/abs/1407.1813}{Zeta functions, Grothendieck groups, and the Witt ring}.
\emph{Bull. Sci. Math.} \textbf{139} (2015), 599--627.

\bibitem[S]{S} V. Strassen.
\href{https://doi.org/10.1007/BF02165411}{Gaussian elimination is not optimal}.
\emph{Numer. Math.} \textbf{13} (1969), 354--356.

\bibitem[Str]{Str} V. Strassen.
\href{https://doi.org/10.1515/crll.1988.384.102}{The asymptotic spectrum of tensors}.
\emph{J. Reine Angew. Math.} \textbf{384} (1988), 102--152.

\bibitem[WZ]{WZ} A. Wigderson and J. Zuiddam.
\href{https://doi.org/10.1090/bull/1879}{Asymptotic spectra: theory, applications, and extensions.}
\emph{Bull. Amer. Math. Soc.} \textbf{63} (2026), 199--331.
\end{thebibliography}
\end{document}